\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{cite,booktabs,array,capt-of}
\newcommand\out{F_{\rm out}}
\newcommand{\readingnote}[1]{\par\smallskip\noindent\begin{minipage}{\linewidth}\small\hrule width 3.2em\vspace{4pt}#1\end{minipage}\par\smallskip}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=0.9in,top=1in,bottom=0.85in]{geometry}
\usepackage{xcolor,graphicx}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\usepackage{embedfile}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}

\newcommand{\Aff}{\operatorname{Aff}}

\newcommand{\val}{\operatorname{val}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\MC}{\operatorname{MaxCut}}
\newcommand{\one}{\mathbf1}

\title{\vspace{-30pt}On the proof of optimal hardness\\of approximation for MaxCut}
\author{Stuart Hadfield\thanks{This note was generated with OpenAI ChatGPT through highly interactive, author-directed review of the cited proofs. AI-assisted checks are not independent peer review or formal verification.}\\[2pt]\small USRA Research Institute for Advanced Computer Science\\[2pt]
\small\href{mailto:shadfield@usra.edu}{\texttt{shadfield@usra.edu}}}
\date{\normalsize 17 December 2026}
\hypersetup{pdftitle={On the proof of optimal hardness of approximation for MaxCut},pdfauthor={Stuart Hadfield},
 pdfsubject={Research note: Direct MaxCut hardness, proof variants and consequences}}
\begin{document}
\embedfile[filespec=OpenAI-Apache-2.0.txt,mimetype=text/plain]{source/THIRD_PARTY_LICENSE_OpenAI.txt}
\embedfile[filespec=Research-Note-NOTICE.txt,mimetype=text/plain]{source/NOTICE.txt}
\maketitle\vspace{-19pt}
\nocite{openai}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
\begin{abstract}
This note explains OpenAI's direct proof of optimal hardness of approximation
for MaxCut, independent of the Unique Games Conjecture. We retain the
original construction based on a tree of lookup tables and simplify the
extraction and decoding arguments. Centering the cross terms in a Fourier
hashing estimate removes the need for truncation and reduces the sufficient
table size from $O(\zeta^{-10})$ to $O(\zeta^{-2})$ for a target mass
fraction $\zeta$. A local decoder recovers labels for the underlying affine
2-to-1 game using a coordinate on which the shared context is constant,
with a success bound linear in the extraction score. We also give a
Walsh-character construction for removing edge weights. We derive the
hardness of approximating Min-UnCut and extend the direct reduction to
the full MaxCut approximation curve of O'Donnell and Wu. The proof is
self-contained apart from explicitly stated results from the literature.
\end{abstract}

\section*{Overview}
In MaxCut, the goal is to divide the vertices of a graph into two groups
so that as many edges as possible run between them. The problem arises
in statistical physics and circuit layout~\cite{gw}. Finding a maximum
cut is NP-hard, so a natural question is how large a fraction of the
optimum a polynomial-time algorithm can guarantee on every graph.

The Goemans--Williamson algorithm~\cite{gw} achieves a guaranteed
approximation ratio of about $0.87857$ in expectation. On individual graphs it can
do much better. OpenAI gives a direct argument~\cite{openai} that
improving this worst-case ratio by any fixed amount is NP-hard, even
for unweighted graphs. A deterministic polynomial-time algorithm with
such a guarantee would therefore solve Boolean satisfiability in
polynomial time.

The proof starts with a labeling problem. Each constraint specifies
which pairs of labels two variables may receive, and each variable
must keep the same label across all its constraints. The proof builds a graph
in which a labeling that satisfies almost all the constraints gives a
large cut. The harder step is to go in reverse. This note explains how
Fourier analysis reveals enough information in a cut above a certain
threshold to recover a labeling that satisfies a fixed positive
fraction of the total constraint weight.

\paragraph{Status (17 December 2026).}
This is an unrefereed exposition with proof variants. OpenAI describes
its released manuscripts as ``raw research data''~\cite{openai-release}.
The community record reports a 26 October Comparator acceptance of
OpenAI's MaxCut Lean development, with statement-to-paper correspondence
unaudited~\cite{community-maxcut}. The Lean proof uses translation Unique Games~\cite{openai-formalization}, so that check
does not cover the direct tree argument or the variants in this note.

\begingroup\linespread{.96}\selectfont
\section{Purpose and proof plan}\label{sec:intro}
This note is an exposition of the direct proof of optimal MaxCut hardness
based on recent results of OpenAI~\cite{openai}. We simplify several steps
of the analysis, improve quantitative bounds and extend the argument to
the full MaxCut approximation curve. Appendix~\ref{app:comparison} compares
our analysis with the original proof and version 1.0 of this note.

An $\alpha$-approximation for MaxCut returns a cut whose value is at least
$\alpha$ times the optimum. The Goemans--Williamson approximation ratio~\cite{gw} is
\[
 \alpha_{\rm GW}=\min_{0<t<1}\frac{1+B(t)}{1+t}
       =0.878567\ldots,\qquad B(t)=\frac{2}{\pi}\arcsin t.
\]
For every fixed $\eta>0$, the Goemans--Williamson algorithm achieves an
expected ratio of at least $\alpha_{\rm GW}-\eta$ using finite-precision
optimization and rounding~\cite{gw}. Feige and Schechtman~\cite{feige}
proved a matching integrality gap for the standard semidefinite
relaxation (SDP). This limits the guarantee one can prove by comparing
the cut to the SDP value. Could an algorithm do better when measured
against the true optimum?

H\aa stad's theorem and the gadgets of Trevisan, Sorkin, Sudan, and
Williamson~\cite{hastad,tssw} establish NP-hardness for ratios above
$16/17=0.941176\ldots$. Assuming the Unique Games Conjecture, Khot,
Kindler, Mossel, and O'Donnell (KKMO)~\cite{kkmo} lowered this threshold
to $\alpha_{\rm GW}$. OpenAI's direct proof~\cite{openai} reaches the
same threshold starting from the published affine 2-to-1 Games
construction~\cite{dkkms}.

\begin{theorem}[OpenAI's optimal MaxCut hardness theorem]\label{thm:main}
For every fixed $\alpha_{\rm GW}<\alpha\le1$, approximating MaxCut
within a factor of $\alpha$ is NP-hard, even for simple unweighted graphs.
\end{theorem}

Thus no deterministic polynomial-time algorithm can improve the
worst-case ratio by a fixed amount unless $\mathrm P=\mathrm{NP}$.
The direct proof shares the Gaussian threshold and the use of
Majority Is Stablest with the earlier conditional proof~\cite{kkmo,moo}.
One can also obtain the theorem by combining OpenAI's separate Unique
Games result~\cite{openai-ugc} with KKMO. The argument here is
independent of that result (see also Moshkovitz~\cite[p.~2]{mosh}).

\paragraph{From cuts back to labels.}
In a Unique Game, a label at either end of an edge determines the
required label at the other end. In the affine 2-to-1 game, each right
label has two possible left labels. A choice that works on one edge
may fail on another, and the left endpoint must give the same answer
on every incident edge.

OpenAI uses a tree of lookup tables to generate a word with one sign
per label.
A labeling that satisfies nearly all the constraints gives a large cut.
In the reverse direction, Majority Is Stablest tells us that if the cut
is large enough, some \emph{table entry} has appreciable influence on
the cut decision. The challenge is to recover a \emph{game label}
from this information. The table has a fixed number of entries even
as the number of possible labels grows.

\paragraph{Two simplifications.}
We retain OpenAI's tree and simplify the two steps that recover labels.
The first is \emph{extraction}. Many labels can influence the same entry.
If each carries little Fourier mass, hashing is unlikely to concentrate their
mass at one entry. Centering the cross terms removes both truncations.
The $L^2$ triangle inequality then gives a lower bound on the expected mass
of the best label without a second threshold. For a target fraction $\zeta$ of total mass,
$O(\zeta^{-2})$ entries suffice, down from $O(\zeta^{-10})$ in~\cite{openai}.
This order is sharp for general arrays under the dispersion condition in
Appendix~\ref{app:hash-size}.

The second step is \emph{decoding}. We repeat the game and
sample a collection of random affine functions, the \emph{context},
before drawing the game edge. We look for a coordinate that all these
functions ignore. At such a coordinate the left endpoint can
reconstruct the context without knowing the edge's affine map.
This avoids planting a special coordinate and comparing two context
distributions.

The left endpoint samples a label using its local Fourier masses.
The right endpoint knows its question but not which incident edge was
drawn, so it chooses the label with the largest conditional average
mass. The source also maximizes on the right~\cite[Eq.~(8.2)]{openai}.
It first averages and smooths the functions, then computes the mass.
We remove the smoothing and average the masses themselves. The resulting
success bound is linear in the extraction score. For a gate with $s$ child pairs,
counting only lifts with common pair sums also improves the affine
restriction factor from $2^{2s}$ to $2^{s+1}$.

\paragraph{Guide to the proof.}
For a short account of the tree test, hashing and decoding, see Latent
Seminar~\cite{latent-seminar}. We give the proofs specific to the
reduction. References to numbered results in OpenAI's manuscript use
the manuscript dated 23 September 2026 and released on 6 October. The community revision~\cite{community-maxcut}
adds context on the Unique Games route and corrects cross-references
without changing theorem numbers.

Section~\ref{sec:inputs} states the two main inputs, Majority Is Stablest
and the affine game gap. Sections~\ref{sec:tree}--\ref{sec:test} construct
the graph and show how satisfying labels give a large cut.
Sections~\ref{sec:structure}--\ref{sec:mc-extract} extract label mass,
and Section~\ref{sec:decode} decodes the labels.
Section~\ref{sec:closure} chooses the parameters in the required order,
completes the proof and derives the Min-UnCut consequence
(Corollary~\ref{cor:min}).

Appendices~\ref{app:analytic}--\ref{app:unweighted} give the analytic
estimates, derive the affine game from published PCP and Grassmann
results, and remove edge weights. Appendix~\ref{app:curve} uses the
test of O'Donnell and Wu~\cite{ow} to extend the argument to the full
MaxCut approximation curve (Corollary~\ref{cor:curve}).
Table~\ref{tab:comparison} in Appendix~\ref{app:comparison} compares
the bounds with OpenAI's proof and version 1.0 of this note.

\section{Notation and the two starting ingredients}\label{sec:inputs}
Table~\ref{tab:notation} collects the notation for the reduction.
All vector spaces are finite. Expectations on a vector space or Boolean
cube are uniform unless stated otherwise. Fourier coefficients use
probability normalization. A norm integrates only the variables in its
subscript. The other variables are fixed. All logarithms are natural
unless a base is displayed. We use \emph{Fourier mass} for a sum of
squared Fourier coefficients.

We use two Fourier expansions for different purposes. Coefficients in
the \emph{affine rows} identify candidate game labels. Coefficients in
the \emph{Boolean table entries} measure which entries affect the cut.
The Fourier--Walsh expansion of a gate in Section~\ref{sec:tree} is in its
$s$ argument bits. This differs from expansion in its $2^s$ random
table entries. Write $[s]=\{1,\ldots,s\}$.

\paragraph{Affine rows and labels.}
Let $A$ be an affine space over $\F$, and let $H=\Aff(A,\F)$ be the
vector space of affine forms, including the constant form $1$.
Evaluation identifies the points of $A$ with
\[
 A=\{q\in H^*:q(1)=1\},\qquad \chi_q(h)=(-1)^{q(h)}.
\]
Indeed, if $h(a)=h_0+\sum_i h_i a_i$, every functional with $q(1)=1$
has the form $q(h)=h_0+\sum_i h_i a_i$ for a unique $a$.
We call these functionals \emph{labels}. A nonzero functional need not
be a label. For rows $R\in H^k$ and an index $C=(q_1,\ldots,q_k)$, set
\[
 \widehat f(C)=\E_R\!\left[f(R)\prod_i\chi_{q_i}(R_i)\right],
 \qquad |C|=\#\{i:q_i\ne0\}.
\]
Parseval says $\sum_C|\widehat f(C)|^2=\E_R[|f(R)|^2]$.
The operator $T_r$ retains each row with probability $r$ and replaces it
by a fresh uniform row otherwise. It preserves the range $[-1,1]$ and
multiplies coefficient $C$ by $r^{|C|}$. Equivalently, it adds an independent
increment that is zero with probability $r$ and uniform otherwise.

\paragraph{Boolean table entries.}
For $h:\{-1,1\}^{\Omega}\to\mathbb R$, write
$h(x)=\sum_{S\subseteq\Omega}\widehat h(S)\prod_{a\in S}x_a$.
Set
\[
 \Inf_a^{\le K}(h)=\sum_{\substack{S\ni a\\|S|\le K}}|\widehat h(S)|^2,
 \qquad \Stab_t(h)=\sum_S t^{|S|}|\widehat h(S)|^2.
\]
The unrestricted influence is $\Inf_a(h)$.
For Boolean $h$, it is the probability that flipping entry $a$ changes
the output. The squared-coefficient definition also applies to real $h$.
If $P_{\le K}$ keeps only degrees at most $K$, then
$\sum_a\Inf_a(P_{\le K}h)\le K\|h\|_2^2$.
For $t$-correlated uniform bits, stability is the expected product
$\E[h(x)h(x')]$. It is nonnegative when $t\ge0$.

\begin{lemma}[Degree-cutoff Majority Is Stablest]\label{lem:mis}
For $0<t<1$ and $\xi>0$, there are $K\ge1$ and $0<\tau\le1$, depending
only on $t,\xi$, such that every mean-zero
$h:\{-1,1\}^{\Omega}\to[-1,1]$ satisfies
\[
 \Inf_a^{\le K}(h)<\tau\text{ for all }a
 \quad\Longrightarrow\quad \Stab_t(h)\le B(t)+\xi.
\]
\end{lemma}
The proof is in Appendix~\ref{app:analytic}.

\paragraph{The game.}
A game $G$ has finite question sets $X,Y$, a rational edge probability law
$\lambda$, and a constraint $\pi_e$ on each edge $e=(x,y)$.
Its value is the largest probability of $\pi_e(a_x)=a_y$ over endpoint
labels. Parallel edges may carry different maps. Zero-marginal questions
are discarded. Write $\lambda_Y$ for the right marginal and
$\lambda(e\mid y)$ for the conditional edge law.

\begin{proposition}[The precise affine input]\label{prop:affine}
For every fixed $0<b<1$, there is an integer $n=n(b)\ge1$ such that,
for every fixed $0<a<1-b$, it is NP-hard to distinguish games of value
at least $1-a$ from games of value at most $b$. Every map is a surjective
affine map $\F^{n+1}\to\F^n$.
\end{proposition}

Appendix~\ref{app:affine} derives this statement from the published
2-to-1 construction \cite{dkkms}, with the needed conditioning and
parameter order. We need $b\to n\to a$ because the repetition length depends on $n$
and in turn determines how small $a$ must be. The affine structure permits the row substitutions
used below. Perfect satisfiability of these affine constraints is decidable by Gaussian elimination,
which is why the YES promise allows a positive error.

\par\endgroup
\begingroup\setlength\parindent{0pt}\setlength\parskip{6pt}
\par\medskip\noindent\begin{minipage}{\linewidth}\centering\captionof{table}{Notation for the reduction}\label{tab:notation}\medskip\par\begin{minipage}{\linewidth}
\setlength\parskip{6pt}The cut is given a word. The proof has access to the random rows and tables that generated it. Its task is to recover a game label from the way the cut responds to those hidden variables.

\begingroup\small
\renewcommand\arraystretch{1.10}
\begin{tabular}{@{}p{.28\linewidth}@{\hspace{9pt}}p{.695\linewidth}@{}}
\toprule
\textbf{Game and graph test} & \textbf{Sections 2--4}\\
$X,Y,\lambda$ & Left and right question sets and the probability law on edges $e=(x,y)$. The map $\pi_e$ sends left labels to right labels.\\
$a,b,n,T$ & YES error, NO value bound, dimension of a right label over $\F$, and number of game coordinates.\\
$B=(\F^{n+1})^T,\ A=(\F^n)^T$ & Left and right label spaces for the repeated questions. A vertex word is indexed by $B$ after composition with $\pi_e$.\\
$t,\ B(t)=2\arcsin(t)/\pi$ & Correlation of paired signs on the slice and the sign correlation for standard Gaussians of correlation $t$.\\
\midrule
\textbf{Tree and slice} & \textbf{Sections 3--5}\\
$s,m,\ k=(2s)^m,\ d=s^m$ & Pairs per gate, tree depth, leaves in the tree and leaves in a single monomial, respectively.\\
$R\in H^k,\ F=(F_v)_v$ & Rows in $H=\mathrm{Aff}(A,\F)$ and gate tables. The output word $W(R,F)$ has one sign per point of $A$.\\
$D,\ F_D,\ \out$ & Random slice, its gate tables and all other tables. For slice stability only $F_D$ varies.\\
$N=2^{m-1},\ h=2^s$ & Maximum number of gates on a slice and entries per gate. A slice at depth $J$ has $2^J h$ sign variables.\\
$\mu,\ r=1-\mu/d$ & Smoothing parameter and probability of retaining each row in each copy. $T_r$ averages over these row updates.\\
\bottomrule
\end{tabular}
\endgroup
\end{minipage}\end{minipage}\par
\par
\noindent\begin{minipage}{\linewidth}
\centering Table~\ref{tab:notation}: Notation for the reduction \textit{(continued)}\par\medskip
\begin{minipage}{\linewidth}
\begingroup\small
\renewcommand\arraystretch{1.10}
\begin{tabular}{@{}p{.28\linewidth}@{\hspace{9pt}}p{.695\linewidth}@{}}
\toprule
\textbf{Labels and scores} & \textbf{Sections 5--9}\\
$q\in H^*,\ q(1)=1$ & Evaluation at a point of $A$. Here $1$ is the constant affine form. A general row frequency need not be an evaluation.\\
$L,\ \Gamma,\ c=k-2s$ & At a chosen gate $v$, the $2s$ free shifts and the $c$ remaining rows in the new coordinates of Lemma~\ref{lem:tf-free-shifts}.\\
$K,\tau,\eta$ & Slice Fourier degree cutoff, influence threshold and lower bound on the probability of finding an influential entry.\\
$\Lambda,\beta$ & Lower bounds on retained influence in~\eqref{eq:mc-extract-influence} and on expected maximum label mass in~\eqref{eq:mc-extraction-score}, respectively.\\
$Z=(D,v,\Gamma,\out)$ & Public data for decoding. Sample $D$ as in Section 3, then $v$ uniformly in $D$, with independent uniform context rows and outside tables conditional on $D,v$.\\
$p_0=2^{-nc}$ & Probability that all $c$ context rows ignore a specified coordinate. Constants in the rows are unrestricted.\\
\bottomrule
\end{tabular}
\endgroup\par\smallskip
\textbf{Two uses of a gate table.} A fixed table is a function of $s$ input bits. When the table itself is sampled, its $2^s$ entries are independent signs. Expanding the former gives the tree traversal. Expanding in the latter identifies an influential entry.
\par\end{minipage}\end{minipage}\par\medskip\endgroup


\section{Generating words with a tree}
\label{sec:tf-tree}\label{sec:tree}
Fix $s\ge2$ and a depth $m\ge1$.  Use a complete $2s$-ary tree whose
children at each node are arranged in pairs $(g,0),(g,1)$, $g\in[s]$.
There are $k=(2s)^m$ leaves.  A leaf $i$ carries an affine row $R_i\in H$,
and an internal node $v$ carries an arbitrary sign table
$F_v:\mathbb F_2^s\to\{-1,1\}$.  For each $a\in A$, give leaf $i$ the
sign $(-1)^{R_i(a)}$. Each child pair supplies one input bit to the
gate table. The prefactor below makes every term of the gate expansion
select exactly one child from each pair. A gate with child signs $Z_{g,b}$ outputs
\begin{equation}
 \left(\prod_{g=1}^s Z_{g,0}\right)F_v(z),
 \qquad (-1)^{z_g}=Z_{g,0}Z_{g,1}.
 \label{eq:tf-gate}
\end{equation}
The root signs form the word $W(R,F)\in\{-1,1\}^A$.
Thus $s$ counts child pairs, $m$ is tree depth, $k=(2s)^m$ counts leaves,
and $d=s^m$ is the degree of each leaf monomial below.

\readingnote{\textbf{Reading~\eqref{eq:tf-gate}.} In a Walsh term, including bit $g$ multiplies the prefactor's $Z_{g,0}$ by $Z_{g,0}Z_{g,1}$, leaving $Z_{g,1}$. Omitting it leaves $Z_{g,0}$. The traversal follows one child in every pair and the slice follows both children in one pair. Their unique intersection accounts for a single factor of $t$ in~\eqref{eq:tf-correlation}.}

The slice chooses the gate tables whose entries will be correlated in
the graph test. Choose a depth $J$ uniformly
from $\{0,\ldots,m-1\}$.  At each reached node above depth $J$, independently choose
one child pair uniformly and continue through both of its children.
The reached nodes at depth $J$ constitute $D$.  Thus $|D|=2^J$, and a
fixed node at depth $j$ belongs to $D$ with probability $s^{-j}$,
conditional on $J=j$. Figure~\ref{fig:tree-traversals} illustrates the
intersection property used in the next lemma.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.94\linewidth]{fig/tree_traversal.pdf}
\caption{Complementary traversals for $s=2$ and $m=2$.
The blue monomial traversal selects one child from each pair, reaching
$d=4$ of the $k=16$ leaves. The orange circles mark a possible slice
$D$ at depth one, obtained by following both children of the first
pair. The traversal meets the slice at exactly one node, $v_{1,0}$.}
\label{fig:tree-traversals}
\end{figure}

\begin{lemma}[Complementary traversals]\label{lem:tf-traversals}
For fixed tables, the root is a multilinear polynomial in the leaf
signs, with every monomial of degree $d=s^m$.  Each monomial selects
one child from every pair at every node it visits.  Its traversal
meets each possible slice at exactly one node.  Hence negating all
tables on a slice negates the whole word.

Choose uniform tables $F$, and obtain $F'$ by keeping the tables
outside a fixed slice $D$ unchanged and independently coupling each
entry on $D$ with correlation $t\in[-1,1]$.  Choose uniform rows $R$, and
independently retain each row with probability $r$ in each of two
copies, replacing it otherwise by a fresh uniform row.  For every
$a\in A$,
\begin{equation}
 \mathbb E[W(R^{(1)},F)(a)W(R^{(2)},F')(a)\mid D]=t r^{2d}.
 \label{eq:tf-correlation}
\end{equation}
In particular, if $r=1-\mu/d$ and $0<\mu<1/2$, then
$r^{2d}\ge1-2\mu$.
\end{lemma}
\begin{proof}
The Walsh expansion of a gate table in its argument is
$F_v(z)=\sum_{I\subseteq[s]}\widehat F_v(I)(-1)^{\sum_{g\in I}z_g}$.
Its term indexed by $I$ becomes
\[
 \widehat F_v(I)\prod_{g\notin I}Z_{g,0}\prod_{g\in I}Z_{g,1}.
\]
Iterating gives
$W_F(x)=\sum_P a_P(F)\prod_{i\in P}x_i$, where every selected leaf set
has size $s^m$.  A selected leaf set determines the traversal, since
an unselected child contains no selected leaves.  The coefficient
$a_P$ is the product of one Walsh coefficient of each visited table.
At a node shared by the monomial traversal and the slice exploration,
one exploration keeps one child of each pair and the other keeps
both children of one pair.  Their intersection contains exactly one
child.  Induction gives exactly one common node at the slice depth,
so $a_P$ contains exactly one factor from a slice table.

For a noised slice table,
$\mathbb E[\widehat F'_v(I)\mid F_v]=t\widehat F_v(I)$. All other
factors of $a_P$ remain unchanged.  Thus
$\mathbb E[a_P(F')\mid F,D]=t a_P(F)$.
At a fixed label, the leaf signs in the two row copies are independent
across leaves, are unbiased, and have correlation $r^2$.  Distinct
leaf monomials therefore have zero cross-correlation, while matching
ones have correlation $r^{2d}$.  Since the root is Boolean, Parseval
gives $\sum_P a_P(F)^2=1$, proving \eqref{eq:tf-correlation}.
The last bound is Bernoulli's inequality.
\end{proof}

A \emph{function of the word} has the form
\begin{equation}
 f(R,F)=\varphi(W(R,F)).\label{eq:tf-word-function}
\end{equation}
It sees the resulting word, rather than its generating rows and
tables.  Let $T_r$ independently retain each row with probability $r$
and otherwise replace it uniformly, and put $\bar f=T_rf$.
If $\varphi$ is odd, both $f$ and $\bar f$ change sign when all tables
on a slice are negated.  They consequently have mean zero as functions
of the slice entries, even after all rows and outside tables have
been fixed.  Row smoothing preserves the range $[-1,1]$.

\section{The graph test}\label{sec:test}
Fix a rational $0<t<1$, tree parameters $s,m$, and a rational
$0<\mu<1/2$. Put $r=1-\mu/d$, where $d=s^m$.
For an affine game from Proposition~\ref{prop:affine} and a repetition
length $T$, let
\[
 B=(\F^{n+1})^T,\qquad A=(\F^n)^T,\qquad H=\Aff(A,\F).
\]
For each $x\in X^T$ and word $w\in\{-1,1\}^{B}$, make a vertex $(x,w)$.
An arbitrary cut is a family of sign functions $\sigma_x(w)$.
It sees the word and the left question tuple only.

To sample an edge, proceed as follows.
\begin{enumerate}
\item Sample $y\in Y^T$ from $\lambda_Y^{\otimes T}$ and, independently
conditional on $y$, two edge tuples $e,e'$ from $\lambda^{\otimes T}(\cdot\mid y)$.
They have left endpoints $x,x'$ and coordinatewise maps $\pi_e,\pi_{e'}$.
\item Independently sample the random slice $D$. Outside $D$ use the same
uniform tables $F,F'$. On $D$, draw a pair of unbiased signs with correlation $t$ for each entry,
independently across entries and tables.
\item Sample uniform common rows $R\in H^k$, and independently resample
them in the two copies with retention $r$, giving $R_1,R_2$.
\item Output the unordered edge
\[
 \bigl(x,W(R_1,F)\circ\pi_e\bigr),\qquad
 \bigl(x',-W(R_2,F')\circ\pi_{e'}\bigr).
\]
\end{enumerate}
Weights are the probabilities of these outcomes, aggregated at each
unordered pair. Initially loops are allowed and the total weight is one.
Their removal is addressed in Appendix~\ref{app:unweighted}.

\readingnote{\textbf{What the cut sees.} The two evaluations receive only their own left question tuple and word. Conditional on $y,D,R,\out$, the edge draws and row updates are independent across copies. The remaining dependence is exactly the coupling of the two slice tables. This is why Lemma 4.2 takes stability in $F_D$ alone.}

\begin{lemma}[Completeness]\label{lem:complete}
If the game has value at least $1-a$, this graph has a cut of value at least
\[
 (1-2Ta)\frac{1+t r^{2d}}2\ge\frac{1+t}{2}-t\mu-2Ta.
\]
\end{lemma}
\begin{proof}
Evaluate the word at the tuple of left labels, setting
$\sigma_x(w)=w(a_{x_1},\ldots,a_{x_T})$.
All $2T$ constraints are satisfied with probability at least $1-2Ta$.
On that event the queries evaluate at the same projected label in $A$.
The correlation identity for the tree gives cut probability
$(1+t r^{2d})/2$. Off the event the cut contribution is nonnegative.
Finally $r^{2d}\ge1-2\mu$. If $1-2Ta<0$, the first bound is automatic.
\end{proof}

\paragraph{A large cut gives excess stability.}
For a cut $\sigma$, define its even and odd parts by
\[
 \sigma_x^{\rm ev}(w)=\frac{\sigma_x(w)+\sigma_x(-w)}2,
 \qquad \sigma_x^{\rm od}(w)=\frac{\sigma_x(w)-\sigma_x(-w)}2.
\]
For fixed edge and question tuples define
\[
 G_e(R,F)=\sigma_{x(e)}^{\rm od}(W(R,F)\circ\pi_e),\qquad
 G_y=\E_{e\mid y}[G_e],\qquad \overline G_y=T_r G_y.
\]
Define $A_y,\overline A_y$ similarly using the even part.
All these functions lie in $[-1,1]$. Also
$G_y=\varphi_y(W)$ for an odd function $\varphi_y$.
Thus $\overline G_y$ has mean zero in the slice entries when
$y,D,R,F_{\rm out}$ are fixed.

\begin{lemma}[Stability identity]\label{lem:test-stability}
For every cut,
\[
 \operatorname{cut}(\sigma)=\frac12+\frac12\E[\Stab_t(\overline G_y)]
                                  -\frac12\E[\Stab_t(\overline A_y)]
 \le\frac12+\frac12\E[\Stab_t(\overline G_y)].
\]
The expectation is over $y,D,R,F_{\rm out}$. Stability is in the
slice-table entries.
\end{lemma}
\begin{proof}
Condition on these data. Averaging the independent edges and row
resamplings gives first-query sign $\overline A_y+\overline G_y$ and
second-query sign $\overline A_y-\overline G_y$ on correlated slice
inputs. Under simultaneous negation of all slice entries, $\overline A_y$ is even and
$\overline G_y$ is odd. Their Fourier supports are disjoint, so the mixed terms vanish. The expected
sign product is $\Stab_t(\overline A_y)-\Stab_t(\overline G_y)$.
A cut edge has indicator $(1-\text{sign product})/2$.
Nonnegativity of stability proves the inequality.
\end{proof}

\section{Finding labels in the row coefficients}
\label{sec:tf-fourier}\label{sec:structure}
\subsection{A common index at each gate}
For a node $v$, define a set of leaves $P(v)$ recursively. At a leaf
use that leaf, and at an internal node use the union of the two sets
for its first child pair.  Adding $h$ to every row in $P(v)$ multiplies
that subtree's output at $a$ by $(-1)^{h(a)}$.  Indeed, multiplying both
children of one pair by this sign preserves every input bit $z_g$
and multiplies the prefactor in \eqref{eq:tf-gate} by that sign.

For a full row Fourier index $C=(q_i)_{i=1}^k$, write
\[
 \chi_C(R)=\prod_i\chi_{q_i}(R_i),\qquad
 |C|=\#\{i:q_i\ne0\},\qquad q_v=\sum_{i\in P(v)}q_i.
\]
Let $q_{v,g,b}$ be the corresponding index at child $(g,b)$.  The
Fourier coefficient at fixed tables is $\widehat f_C(F)$. Smoothing
multiplies it by $r^{|C|}$.

\begin{lemma}[Gate symmetries]\label{lem:tf-symmetries}
Every nonzero row Fourier coefficient of a function of the word
satisfies, at every gate,
\begin{equation}
 q_{v,g,0}+q_{v,g,1}=q_v\qquad(g\in[s]).\label{eq:tf-common}
\end{equation}
Negating $F_v$ multiplies this coefficient by $(-1)^{q_v(1)}$.
Replacing $F_v(u)$ by $F_v(u+z)$ multiplies it by
$(-1)^{\sum_g z_gq_{v,g,1}(1)}$.
These identities remain valid after row smoothing, row Fourier projections,
and projection to any collection of total Fourier degrees in the
entries of whole gate tables.
If $\varphi$ is odd, every supported index moreover has
$q_{\mathrm{root}}(1)=1$ and $|C|\ge d$.
\end{lemma}
\begin{proof}
Shifting the generators of both children in pair $g$ has the same
effect on the word as shifting $P(v)$.  Their characters on a
nonzero Fourier coefficient must therefore agree for every $h\in H$,
which proves \eqref{eq:tf-common}.  Negating $F_v$ has the same effect
as adding the constant row $1$ on $P(v)$.  Translating its argument
by $z$ has the same effect as adding $1$ on the second child's
generator in precisely the pairs where $z_g=1$.  These row
translations give the two stated multipliers.

Row smoothing and row projections act separately on each row Fourier coefficient.
On table entries, an argument translation permutes coordinates and
table negation acts diagonally on their Fourier characters.  Both
preserve total degree in whole gate tables, proving the commutation
claims.  If $\varphi$ is odd, adding $1$ on $P(\mathrm{root})$ negates
$f$, so its supported row characters have
$q_{\mathrm{root}}(1)=1$.  At a node with $q_v\ne0$, each of its $s$
pairs has a nonzero child by \eqref{eq:tf-common}.  Induction forces
at least $s^m=d$ nonzero leaf indices.
\end{proof}

\subsection{Keeping one whole index per pair}
When one child carries the whole sum $q_v\ne0$, a single bit tells us
which child it is. Row smoothing limits the mass we lose by discarding
indices that split on a random slice.
Call a row index \emph{unsplit at $v$} if each pair of child indices is
$(q_v,0)$ or $(0,q_v)$.  In particular, when $q_v=0$ all child indices
must be zero.  Let $S_v$ be the orthogonal row Fourier projection
onto these indices.

\readingnote{\textbf{Example for Section 5.2.} For $q_v=q\ne0$, both $(q,0)$ and $(u,q+u)$ sum to $q$. If $u\notin\{0,q\}$, the second pair splits the index. When $q_v=0$, even $(u,u)$ with $u\ne0$ is split.}

\begin{lemma}[The cost on a random slice]\label{lem:tf-projection}
Suppose $|f|\le1$ in \eqref{eq:tf-word-function} and $\varphi$ is odd.
Set $r=1-\mu/d$ with $0<\mu<1/2$. Then
\begin{equation}
 \E_D[\sum_{v\in D}\|(I-S_v)\bar f\|_{2,R,F}^2]
 \le\frac{s r^{2d}}{2e m d(-\log r)}
 \le\frac{s e^{-2\mu}}{2e m\mu}.
 \label{eq:tf-projection-odd}
\end{equation}
The bounds also hold after averaging over any background parameter
chosen independently of the random slice.
\end{lemma}
\begin{proof}
Fix a supported index $C$.  Let $N_j$ count nonzero node indices at
depth $j$, and let $B_j$ count nodes there where the index is split.
A nonzero parent has at least $s$ nonzero children. If split, it has
at least one extra.  A zero parent has no required nonzero children,
but if split it has at least two.  Thus
$B_j\le N_{j+1}-sN_j$.  Given $J=j$, each node at depth $j$ lies in
the slice with probability $s^{-j}$. Averaging over depths gives
\begin{equation}
 \E_D[\sum_{v\in D}\mathbf1_{\{C\text{ split at }v\}}]
 \le\frac1m\sum_{j=0}^{m-1}\frac{N_{j+1}-sN_j}{s^j}
 =\frac{s}{m}\left(\frac{|C|}{d}-N_0\right).
 \label{eq:tf-telescope}
\end{equation}
Parseval turns the desired projection loss into the average of this
count, weighted by
$r^{2|C|}\E_F[|\widehat f_C(F)|^2]$.
Oddness gives $N_0=1$ and $x=|C|/d\ge1$ by
Lemma~\ref{lem:tf-symmetries}. Parseval also gives
$\sum_C\E_F[|\widehat f_C(F)|^2]\le1$.
Put $\lambda=-2d\log r>0$.
Retaining $-N_0$ in \eqref{eq:tf-telescope} and using
$\max_{x\ge1}(x-1)e^{-\lambda x}=e^{-\lambda-1}/\lambda$
gives the first bound in \eqref{eq:tf-projection-odd}.
Since $\lambda\ge2\mu$, the function $e^{-\lambda}/\lambda$ is at
most $e^{-2\mu}/(2\mu)$, giving the second bound.
The argument is pointwise in the independent background parameter.
\end{proof}

\subsection{Leaving \texorpdfstring{$2s$}{2s} rows free}
Fix a slice and a node $v\in D$. We leave $2s$ row shifts free, one
for each child, and collect the other row information into a
\emph{context} $\Gamma$. The sets $P(v_{g,b})$ are nonempty and disjoint.
In each set choose a fixed representative leaf $i_{g,b}$ and put
$L_{g,b}=R_{i_{g,b}}$. Record every other row in that set minus $L_{g,b}$,
and record all rows outside the sets unchanged. These $k-2s$ recorded
rows form $\Gamma$.

\begin{lemma}[Free shift coordinates]\label{lem:tf-free-shifts}
The map $R\mapsto(L,\Gamma)$ is a linear bijection
$H^k\to H^{2s}\times H^{k-2s}$.  Hence the shifts $L_{g,b}$ are
independent uniform rows after $\Gamma$ is fixed.  A full row index
$C$ induces shift index $Q_{g,b}=q_{v,g,b}$.
At every fixed $\Gamma$, $S_v$ is exactly the shift Fourier
projection onto indices whose pair sums have a common value $q$
and whose pairs are $(q,0)$ or $(0,q)$.
The common-index identity and the two table-action identities of
Lemma~\ref{lem:tf-symmetries} hold separately at this fixed context,
also for the smoothed function.
\end{lemma}
\begin{proof}
Recover a representative row as $L_{g,b}$ and every other row in its
set by adding $L_{g,b}$ to the recorded difference. This proves
bijectivity.  In a row character, the coefficient of $L_{g,b}$ is
the sum of $q_i$ over that set, namely $q_{v,g,b}$.
Group the full Fourier expansion by its shift index $Q$.  Membership
in $S_v$ depends only on $Q$, so this grouping gives its action on
every fixed choice of $\Gamma$.  All full indices in one group have the same
pair sums and the same table-action multipliers, so grouping also
preserves those identities.
\end{proof}

For a fixed $q\ne0$, an unsplit \emph{shift} index is specified
by the subset $I\subseteq[s]$ of pairs placing $q$ in their second child. Its
character is
\[
 \prod_{g\notin I}\chi_q(L_{g,0})
 \prod_{g\in I}\chi_q(L_{g,1}).
\]
On the part odd under negating $F_v$, the common index has $q(1)=1$,
so it is a label and is nonzero.  Translating $F_v$ by $z$ acts on
this character's coefficient by $(-1)^{\sum_{g\in I}z_g}$.
Thus one subset $I$ describes both the selected rows and the gate's
translation character.  This is the local representation needed
for the hashing and label-extraction argument.

\section{A hashing estimate by centering}
\label{sec:mc-hash}

Each label contributes an array of vectors, one per table entry.
After randomly shifting and signing each array, how much squared mass
can their sum concentrate at one entry? The vectors collect the Fourier
coefficients whose squares sum to the entry's influence.
\begin{lemma}[Centered hashing]\label{lem:mc-centered}
Let $H$ be a finite vector space over $\mathbb F_2$, let $\mathcal V$ be a real
Hilbert space, and fix an integer $s\ge1$. Take $c(q,z)\in\mathcal V$ for $q\in H^*$ and
$z\in\mathbb F_2^s$.  Write
\[
 h=2^s,\qquad
 w_q=\sum_z\|c(q,z)\|^2,\qquad M=\sum_qw_q.
\]
Choose $L,J_1,\ldots,J_s$ independently and uniformly in $H$, and set
\[
 J(q)=(q(J_1),\ldots,q(J_s)),\qquad
 U(z)=\sum_q(-1)^{q(L)}c(q,z+J(q)).
\]
Put $w_*=\max_q w_q$ and $\Delta=(M^2-\sum_q w_q^2)/h$.
Then $\mathbb E[\sum_z\|U(z)\|^2]=M$ and
\begin{equation}\label{eq:mc-hash-simple}
 \mathbb E[\max_z\|U(z)\|^2]
 \le w_*+(1+\sqrt2)\sqrt\Delta\le w_*+(1+\sqrt2)M/\sqrt h.
\end{equation}
\end{lemma}

For fixed $M$, increasing $h$ reduces the second term. The first,
$w_*$, is unavoidable since a single label could put all its mass at
one entry. Thus for large $h$, a large expected maximum forces some
label to carry substantial mass.

Pairs of labels with the same sum give cross terms with the same sign.
Centering makes distinct unordered pairs orthogonal in expectation
(Appendix~\ref{app:analytic}). This removes both truncations
in~\cite[Lemma~6.1]{openai} but retains the degree cutoff for Majority
Is Stablest.

\begingroup\setlength\parindent{0pt}\setlength\parskip{6pt}
\subsection*{From an influential entry to a game label}
An entry is one of $2^s$ signs. A label is a point in a space whose dimension can be arbitrarily large. Each candidate label determines a translation of the table from the free rows. Sections 7 and 8 use these translations to turn influence into a strategy for the game.

\textbf{Why centering works (Section 6).}
In the square of the norm in Lemma~\ref{lem:mc-centered}, the pair $q,r$ carries the sign $\chi_{q+r}(L)$. For distinct unordered pairs with the same sum, averaging over $L$ leaves their product unchanged. What remains random is their relative translation. In the notation of Appendix A.2, conditional on $J(q+r)$, this translation is uniform. Subtracting each cross term's spatial mean makes its average under a uniform translation zero. The subtracted term is constant in the position $z$ and has expectation zero over $L$, so this step preserves the expected maximum of the cross-term sum.

\textbf{Which variables are fixed (Section 7).}
First fix $X=(\omega,D,R,\out)$. Here $X$ denotes a tuple of random data, distinct from the game's left question set. Influence averages over the remaining independent signs $F_D$. Thus one can choose an influential entry before drawing those signs. At a chosen gate $v$, the proof uses three projections.
\begin{itemize}
\setlength\itemsep{2pt}\setlength\parskip{0pt}
\item $P^D_{\le K}$ keeps slice monomials involving at most $K$ entries. This bounds the sum of influences by $K$ for a function of squared norm at most one.
\item $S_v$ keeps row frequencies that place the common index wholly on one child of each pair. Lemma~\ref{lem:tf-projection} controls the loss after averaging over the rows and slice.
\item $P_{v,z}$ keeps slice monomials containing entry $(v,z)$. The squared norm of this projection is that entry's influence.
\end{itemize}
The first and third act on tables. The second acts on rows. For the selected entry the comparison in~\eqref{eq:mc-extract-influence} takes place in the table variables at each fixed $X$. This matters because the choice of entry can depend on $R$.

\textbf{What survives (Sections 7--8).}
The even part spreads its influence equally over the $h$ positions. For the odd part, Lemma~\ref{lem:mc-centered} bounds the largest entry influence in terms of the largest label mass. The score passed to the decoder keeps \emph{all} indices with the prescribed pair sum. An affine restriction can merge indices, so retaining this larger class lets Lemma~\ref{lem:decode-affine-restriction} compare the masses before and after restriction.

\textbf{Which average comes first (Section 8).}
For fixed $Z$ and $y$, the right player uses $a_q=\E_{e\mid y}m_q(G_e;Z)$. The score in~\eqref{eq:mc-extraction-score} starts with the smoothed conditional mean. To compare them, Lemma~\ref{lem:decode-desmoothing} averages over the row increments and edges \emph{inside} each Fourier coefficient, then uses convexity of the squared norm. An increment can translate the context, so the comparison of maxima is made after averaging over uniform $\Gamma$.

\textbf{Order of choices (Section 9 and Appendix B).}
The bound $\beta$ must be independent of the label dimension so we can choose the soundness target $b$ first. Appendix B constructs the folded game, converts a successful labeling into an outer-game strategy and checks completeness with the alphabet fixed. Once $b$ fixes $n$, the chance $p_0$ determines how many coordinates suffice to make an abort rare. Only then do we ask for error $a$ small compared with $1/T$. The factor $2^{|B|}$ in the graph size can be enormous, but for fixed gap parameters it is constant as the input game grows.
\par\endgroup

\section{From excess stability to a decoding score}
\label{sec:mc-extract}

Stability above $B(t)$ gives an influential table entry. We show that,
after removing split indices, its influence forces a positive expected
maximum Fourier mass on one label. This is the score needed by the
decoder. Keeping the score directly avoids a separate threshold and
probability estimate for heavy contexts.

Fix an affine label space $A$, and put
$H=\operatorname{Aff}(A,\mathbb F_2)$. A functional $q\in H^*$ is a
label exactly when $q(1)=1$. Let
$\varphi_\omega:\{-1,1\}^A\to[-1,1]$ be odd, where the additional
random parameter $\omega$ is independent of the tree data. Set
\[
 f_\omega(R,F)=\varphi_\omega(W(R,F)),\qquad
 \bar f_\omega=T_rf_\omega,\qquad r=1-\mu/d.
\]
For a node $v$ on the chosen slice, use the $2s$ free shift rows
$L=(L_{g,b})$ and the remaining context $\Gamma$ supplied by
Lemma~\ref{lem:tf-free-shifts}. At fixed
$\omega,D,v,\Gamma,F_{\mathrm{out}}$, define
\begin{equation}\label{eq:mc-label-mass}
 m_q(f;\Gamma,F_{\mathrm{out}})
 =\mathbb E_{F_D}\!\left[
 \sum_{\substack{Q\in(H^*)^{2s}\\Q_{g,0}+Q_{g,1}=q\ (g\in[s])}}
       |\widehat f_{\mathrm{sh}}(Q)|^2\right].
\end{equation}
The hat expands only the free rows. Its coefficients remain functions of
the slice tables. Distinct labels use disjoint Fourier indices, so
\begin{equation}\label{eq:mc-label-mass-sum}
 0\le\sum_{q\in A}m_q(f;\Gamma,F_{\mathrm{out}})\le1
 \quad\hbox{whenever }|f|\le1.
\end{equation}
We keep every index with the prescribed pair sum. The unsplit projection
is used only in the proof. Keeping it out of the conclusion allows
affine restriction in the decoder.

\begin{proposition}[Extraction score]\label{prop:mc-extraction}
Fix $t\in(0,1)$, $0<\delta<1-B(t)$ and $0<\mu<1/2$.
There are tree parameters $s,m$ and a constant $\beta>0$, depending only
on $t,\delta,\mu$, such that
\[
 \mathbb E_{\omega,D,R,F_{\mathrm{out}}}\!\left[
       \operatorname{Stab}^{F_D}_t(\bar f_\omega)\right]
 \ge B(t)+\delta
\]
implies
\begin{equation}\label{eq:mc-extraction-score}
 \mathbb E_{\omega,D,v,\Gamma,F_{\mathrm{out}}}\!\left[
   \max_{q\in A}m_q(\bar f_\omega;\Gamma,F_{\mathrm{out}})\right]
 \ge\beta.
\end{equation}
Here $v$ is uniform on the sampled slice, and the context and outside
tables have their uniform laws conditional on the tree data. One may take
\begin{equation}\label{eq:mc-extract-constants}
 \eta=\frac{\delta}{2(1-B(t))-\delta},\qquad
 \Lambda=(1-1/\sqrt8)^2\eta\tau,\qquad
 N=2^{m-1},\qquad
 \beta=\frac{\Lambda}{2KN}.
\end{equation}
Here $\eta$ is the guaranteed fraction of contexts with excess
stability and $N$ bounds the number of nodes on a slice.
The constants $K,\tau$ are supplied by Lemma~\ref{lem:mis} with error $\delta/2$,
$s\ge2$ is chosen so that
$K(2^{-s}+(1+\sqrt2)2^{-s/2})\le\Lambda/2$, and $m$
is then chosen so that Lemma~\ref{lem:tf-projection} gives total split
loss at most $\eta\tau/8$. None of these choices depends on $\dim A$.
\end{proposition}

\begin{proof}
Oddness makes $\bar f_\omega$ mean zero in the slice bits at every fixed
$\omega,D,R,F_{\mathrm{out}}$. Lemma~\ref{lem:mis}, with error
$\delta/2$, supplies $K\ge1$ and $0<\tau\le1$.
Let $\mathcal E$ be the event that the slice stability exceeds
$B(t)+\delta/2$. Since stability is at most one,
\[
 \Pr[\mathcal E]
 \ge\frac{\delta/2}{1-B(t)-\delta/2}=\eta.
\]
On $\mathcal E$, some slice entry has degree-at-most-$K$ influence at
least $\tau$. Lemma~\ref{lem:score} now gives~\eqref{eq:mc-extraction-score}.
\end{proof}
\begin{lemma}[From influence to score]\label{lem:score}
In the setting above, fix $0<\eta,\tau\le1$, $K\ge1$ and $0<\mu<1/2$.
Choose $\Lambda,N,\beta,s,m$ as in~\eqref{eq:mc-extract-constants} and the conditions following it, using the given $\eta,\tau,K$.
Suppose that on an event $\mathcal E$ of probability at least $\eta$ determined by $X=(\omega,D,R,F_{\rm out})$, some slice entry of $\bar f_\omega$ has degree-at-most-$K$ influence at least $\tau$. Then~\eqref{eq:mc-extraction-score} holds.
\end{lemma}
\begin{proof}
Choose the first such entry $(v_*,z_*)$ in a fixed ordering. Its selection depends only on $X$ since
influence averages over $F_D$.

Let $S_v$ be the unsplit row projection at $v$, and put
$H_v=P_{\le K}^D S_v\bar f_\omega$. By the choice of $m$,
\[
 e_{\mathrm{split}}:=
 \mathbb E_{\omega,D,R,F_{\mathrm{out}}}\!\left[
   \sum_{v\in D}\|(1-S_v)\bar f_\omega\|_{2,F_D}^2\right]
 \le\eta\tau/8.
\]
Write $P_{v,z}$ for the orthogonal projection onto slice Fourier
monomials containing entry $(v,z)$. In the Hilbert space obtained by
integrating both $X$ and the slice tables, set
\[
 A_X=1_{\mathcal E}P_{v_*,z_*}P_{\le K}^{D}\bar f_\omega,
 \qquad
 B_X=1_{\mathcal E}P_{v_*,z_*}H_{v_*}.
\]
Set both vectors to zero outside $\mathcal E$. Their squared norms obey
$\|A\|_2^2\ge\eta\tau$ and
$\|A-B\|_2^2\le e_{\mathrm{split}}$. The table projections are
contractions at each fixed $X$, and the selected node's loss is bounded
by the sum over the slice. The triangle inequality therefore gives
\begin{equation}\label{eq:mc-extract-influence}
 \mathbb E\!\left[
   \sum_{v\in D}\max_z\operatorname{Inf}_{v,z}(H_v)\right]
 \ge\|B\|_2^2
 \ge(\sqrt{\eta\tau}-\sqrt{e_{\mathrm{split}}})^2
 \ge\Lambda.
\end{equation}
This uses the selected projection only after conditioning on $X$, so its
dependence on the rows causes no loss of orthogonality in the table
variables.

Each $S_v$ commutes with the slice Fourier projections and is an
orthogonal projection in the rows. After row integration, dropping it
can only increase influence. At every fixed
$(\omega,D,F_{\mathrm{out}})$,
\begin{equation}\label{eq:mc-extract-total}
 \mathbb E_R\!\left[
   \sum_{v\in D}\sum_z\operatorname{Inf}_{v,z}(H_v)\right]
 \le K.
\end{equation}
Indeed, the total influence of $P_{\le K}^{D}\bar f_\omega$ is at most
$K\|\bar f_\omega\|_{2,F_D}^2\le K$ for each $R$. No pointwise bound
on $H_v$ is needed.

Split $H_v$ into its even and odd parts under negation of the single gate
table $F_v$. Their entry influences add because their slice Fourier
supports are disjoint. On the even part, the common pair sum has
$q(1)=0$. Lemma~\ref{lem:tf-symmetries} and the unsplit condition then
make this part invariant under translations of the table's argument.
All $h=2^s$ entries have equal influence, so
\begin{equation}\label{eq:mc-extract-even}
 \mathbb E\!\left[
   \sum_{v\in D}\max_z\operatorname{Inf}_{v,z}(H_v^{\mathrm{even}})
   \right]\le K/h.
\end{equation}

We describe the odd part at fixed context. An unsplit free-row index is
specified by a label $q$ and a set $I\subseteq[s]$. It puts $q$ in child
1 for $g\in I$, and in child 0 otherwise. Write its coefficient as
$a_{q,I}(F_D)$, and let $\Psi_q=\sum_Ia_{q,I}$. A domain translation
$z$ acts on that coefficient by
\[
 a_{q,I}(F_v(\cdot+z),F_{D\setminus\{v\}})
 =(-1)^{\sum_{g\in I}z_g}a_{q,I}(F_D).
\]
Therefore, with $L_\Sigma=\sum_gL_{g,0}$ and
$J_g=L_{g,0}+L_{g,1}$,
\begin{equation}\label{eq:mc-odd-hash-expansion}
 H_v^{\mathrm{odd}}
 =\sum_{q\in A}(-1)^{q(L_\Sigma)}
       \Psi_q(F_v(\cdot+J(q)),F_{D\setminus\{v\}}).
\end{equation}
The forms $L_\Sigma,J_1,\ldots,J_s$ are independent uniform elements of
$H$ because the map from the $2s$ free rows onto these $s+1$ forms is surjective.
The different $I$ have orthogonal translation characters. Hence
\begin{equation}\label{eq:mc-psi-mass}
 \|\Psi_q\|_{2,F_D}^2
 =\sum_I\|a_{q,I}\|_{2,F_D}^2
 \le m_q(\bar f_\omega;\Gamma,F_{\mathrm{out}}).
\end{equation}
The inequality uses only orthogonal degree, parity, and unsplit
projections at this fixed context.

Influence is a sum of squared table-entry coefficients. Collect these
coefficients into a vector to apply the hashing lemma. Write
$\widehat\Psi_q(B,C)$ for the coefficient using entries
$B\subseteq\mathbb F_2^s$ at $v$ and entries $C$ at the other slice gates.
Index vector coordinates by $(E,C)$ with $0\in E\subseteq\mathbb F_2^s$. For $z\in\mathbb F_2^s$, set
\[
 c(q,z)_{E,C}=\widehat\Psi_q(z+E,C).
\]
Set this vector to zero when $q$ is not a label. Entry sets relative to
$z$ give the same vector space for every $z$, and
\eqref{eq:mc-odd-hash-expansion} gives the exact identity
\[
 \operatorname{Inf}_{v,z}(H_v^{\mathrm{odd}})
 =\left\|\sum_q(-1)^{q(L_\Sigma)}c(q,z+J(q))\right\|^2.
\]
For this array write $w_{v,q}=\sum_z\|c(q,z)\|^2$ and
$M_v=\sum_qw_{v,q}$. Counting the entries in each monomial and using the
degree cutoff gives
\begin{equation}\label{eq:mc-extract-vector-mass}
 w_{v,q}=\sum_{B,C}|B|\,|\widehat\Psi_q(B,C)|^2
 \le K m_q(\bar f_\omega;\Gamma,F_{\mathrm{out}}),
 \qquad M_v\le K.
\end{equation}
The mass identity in Lemma~\ref{lem:mc-centered} identifies $M_v$
with the free-row expectation of the total odd influence at $v$.
Consequently \eqref{eq:mc-extract-total} gives
\begin{equation}\label{eq:mc-extract-conditional-mass}
 \mathbb E\!\left[\sum_{v\in D}M_v\right]\le K.
\end{equation}
For each $v$, its context $\Gamma_v$ is obtained from the same uniform row array by Lemma~\ref{lem:tf-free-shifts}. Put
$A_v=\max_{q\in A}m_q(\bar f_\omega;\Gamma_v,F_{\mathrm{out}})$ and
\[
 a_{\mathrm{score}}
 =\mathbb E\!\left[\frac1{|D|}\sum_{v\in D}A_v\right].
\]
This is exactly the expectation in \eqref{eq:mc-extraction-score},
because $v$ is sampled uniformly on its slice. At fixed context,
Lemma~\ref{lem:mc-centered} and
\eqref{eq:mc-extract-vector-mass} bound the expected maximum odd influence
by $KA_v+(1+\sqrt2)M_v/\sqrt h$. Since $|D|\le N$, $\E[\sum_{v\in D} A_v]\le Na_{\rm score}$.
Adding the even contribution \eqref{eq:mc-extract-even} and using \eqref{eq:mc-extract-influence} and \eqref{eq:mc-extract-conditional-mass}, we obtain
\[
 \Lambda\le KN a_{\rm score}+K\left(\frac1h+\frac{1+\sqrt2}{\sqrt h}\right)
 \le KN a_{\rm score}+\Lambda/2.
\]
Hence $a_{\rm score}\ge\Lambda/(2KN)=\beta$.
\end{proof}

\section{Decoding by conditional Fourier mass}
\label{sec:hidden-decoding}\label{sec:decode}

The right endpoint sees its question but does not receive the constraint on the input edge. We first
remove row smoothing and average the mass of each label over the edges consistent with the right question.
Choosing a maximizer of this average retains the extraction score. We then show how to lift the context so that
the left endpoint can sample a compatible label without seeing the edge map.

Fix the cut tables and write $A=(\F^n)^T$ and $H=\Aff(A,\F)$. For a
slice $D$ and a node $v\in D$, Lemma~\ref{lem:tf-free-shifts} gives
\[
 R\longleftrightarrow(L,\Gamma),\qquad
 L=(L_{g,b})_{g\in[s],\,b\in\{0,1\}}\in H^{2s},\qquad
 \Gamma\in H^c,\qquad c=k-2s.
\]
The coordinate change is linear, preserves the uniform row law, and
commutes with affine pullback. Use the masses from
\eqref{eq:mc-label-mass}. For functions taking values in $[-1,1]$ these masses sum to at most one.

Let $Z=(D,v,\Gamma,F_{\rm out})$ have the law in Proposition~\ref{prop:mc-extraction}, independently of the edge tuple
$e\sim\lambda^{\otimes T}$ with right questions $y$. Write $m_q(f;Z)$ for the mass at the indicated node and context. Recall
$G_y=\E_{e\mid y}G_e$ and $\overline G_y=T_rG_y$ from Section~\ref{sec:test}. Define
\begin{align}
 a_q(y,Z)
   &=\E_{e\mid y}\!\left[m_q(G_e;Z)\right],
 \label{eq:decode-raw-mass}\\
 a_{\max}(y,Z)&=\max_{q\in A}a_q(y,Z).
 \label{eq:decode-raw-score}
\end{align}
Here the conditional law averages over all $T$ edges, including parallel edges with different projections.
We square the Fourier coefficients before averaging over edges. In particular,
$0\le\sum_q a_q(y,Z)\le1$.

\readingnote{\textbf{Why maximize in Section 8?} Given $y,Z$, the right endpoint can average over the unknown edges before choosing a label. Sampling from the same masses would give a term $\sum_q a_q^2$. Choosing a maximizer gives $\max_q a_q$ instead. The left endpoint samples without knowing which label the right chose.}

\subsection{Remove smoothing before decoding}

\begin{lemma}[Raw conditional score]
\label{lem:decode-desmoothing}
Assume the extraction conclusion~\eqref{eq:mc-extraction-score} for $G_y$, with $y\sim\lambda_Y^{\otimes T}$, so that
\[
 \E_{y,Z}\!\left[\max_{q\in A} m_q(\overline G_y;Z)\right]\ge\beta.
\]
Then, under the same law of $(y,Z)$,
\begin{equation}\label{eq:decode-unplanted-score}
 \E_{y,Z}[a_{\max}(y,Z)]\ge\beta.
\end{equation}
\end{lemma}
\begin{proof}
As in~\cite[Lemma~8.1]{openai}, represent resampling by independent increments $E_i$. With probability
$r$ set $E_i=0$ and otherwise draw it uniformly from $H$. Take these increments independently of the
edges and $Z$. In the new coordinates write $E=(E_L,E_\Gamma)$ and put $Z_E=(D,v,\Gamma+E_\Gamma,F_{\rm out})$. To see
why the shift of context matters, display the free rows and context separately. With $F=(F_D,F_{\rm out})$
we have
\[
 \overline G_y(L,\Gamma,F)=\E_{E,e\mid y}[G_e(L+E_L,\Gamma+E_\Gamma,F)].
\]
At fixed $Z$, the mass $m_q$ is the squared norm of a Fourier projection in $(L,F_D)$. Translating $L$ by
$E_L$ only multiplies each coefficient by a sign, whereas translating $\Gamma$ changes the function whose
coefficients are measured. Convexity of the squared norm therefore gives
\[
 m_q(\overline G_y;Z)\le\E_{E,e\mid y}[m_q(G_e;Z_E)]=\E_E[a_q(y,Z_E)].
\]
Maximizing after averaging gives
\[
 \max_q m_q(\overline G_y;Z)\le\max_q\E_E[a_q(y,Z_E)]\le\E_E[a_{\max}(y,Z_E)].
\]
Conditional on $D,v,F_{\rm out}$ and the increments, translation by $E_\Gamma$ preserves the uniform context law.
Averaging over $y,Z$ proves the claim, even though $E_L$ and $E_\Gamma$ can be correlated. Neither endpoint needs to sample the increments.
\end{proof}

\subsection{Restriction of common-pair mass}

\begin{lemma}[Affine restriction of common-pair mass]
\label{lem:decode-affine-restriction}
Let $\rho:\widetilde A\to A$ be an affine surjection with two-element
fibers, write $\iota=\rho^*$, and suppose that $\widetilde f$ has
Fourier support on $2s$ shift indices satisfying
\[
 \widetilde Q_{g,0}+\widetilde Q_{g,1}
 =\widetilde Q_{h,0}+\widetilde Q_{h,1}\qquad(g,h\in[s]).
\]
Set $f(L,F_D)=\widetilde f(\iota L,F_D)$. With contexts and outside
tables fixed,
\begin{equation}
 m_q(f)\le2^{s+1}
 \sum_{\substack{\widetilde q\in\widetilde A\\
                  \rho(\widetilde q)=q}}
      m_{\widetilde q}(\widetilde f)
 \qquad(q\in A).
 \label{eq:decode-affine-restriction}
\end{equation}
\end{lemma}
\begin{proof}
The dual restriction $\iota^*$ has one-dimensional kernel
$\{0,\lambda\}$. Choose one lift of a base index $Q$ with a common
pair sum. Lift the common sum first, then lift one member of each pair
and obtain the other by subtraction. Every
coordinatewise lift has the form
$\widetilde Q_{g,b}=\widetilde Q^0_{g,b}+u_{g,b}\lambda$.
Common pair sums require all $u_{g,0}+u_{g,1}$ to equal one common bit.
There are exactly $2^{s+1}$ compatible choices. Fourier restriction
adds their coefficients, so Cauchy--Schwarz gives the displayed factor.
Summing over base indices and averaging over $F_D$ counts every
compatible lift once. Its common pair sum $\widetilde q$ is a label because
$\iota(1)=1$ implies $\widetilde q(1)=q(1)=1$, and
$\rho(\widetilde q)=q$.
\end{proof}

The factor uses the common-pair support already forced by the gate.
It improves the source's unrestricted $2^{2s}$ lift count
\cite[Lemma 8.3]{openai} to $2^{s+1}$.

\subsection{Choose a clean coordinate}

Each context row has a constant coefficient and $T$ blocks of $n$
linear coefficients. Coordinate $a$ is \emph{clean} when its linear
block vanishes in every context row. For example, the row
$\gamma(z)=\gamma_0+\sum_{a=1}^T u_a\cdot z_a$ does not depend on
$z_{a^*}$ when $u_{a^*}=0$. At a clean coordinate this holds for all
$c$ rows, so changing that coordinate's affine map leaves the context
unchanged. Under uniform $\Gamma$, the clean
events are independent across coordinates and each has probability
\begin{equation}
 p_0=2^{-nc}=2^{-n(k-2s)}.
 \label{eq:decode-plant-probability}
\end{equation}
Constants are unrestricted. A related use of vanishing coefficients appears in OpenAI's Min-UnCut
proof~\cite[Lemma~5.2, pp.~24--25]{minuncut}, which hides several coordinates at once. Here a single clean coordinate suffices.

\begin{proposition}[Decoding with a maximizing right endpoint]\label{prop:decode-value}
Under the hypothesis of Lemma~\ref{lem:decode-desmoothing},
\begin{equation}
 \val(G)\ge2^{-(s+1)}
 \left[\beta-(1-p_0)^T\right].
 \label{eq:decode-game-value}
\end{equation}
In particular, $\val(G)\ge 2^{-(s+2)}\beta$ whenever
\begin{equation}
 (1-p_0)^T\le\beta/2.
 \label{eq:decode-repeat-threshold}
\end{equation}

\end{proposition}
\begin{proof}
Draw $Z$ publicly before the input edge. Mark the first clean coordinate $a^*$ if one exists.
Otherwise set $a^*=1$ and declare an abort, in which case both endpoints return fixed labels.

Insert the random input edge $e_0=(x_0,y_0)$ at $a^*$ and publicly sample independent game edges
at the other $T-1$ positions. Given $Z$, the resulting tuple $e$ has law $\lambda^{\otimes T}$, since its marked position
is fixed and every position has the same edge law. We define this tuple even on aborts to keep the averaging law unchanged.

If a clean coordinate exists, the right endpoint forms its tuple $y$ and takes
\[
 q^*(y,Z)\in\arg\max_{q\in A}a_q(y,Z),
\]
breaking ties by a fixed ordering of $A$. It returns the marked component of $q^*$. Only the right
questions of the auxiliary edges enter this choice. The entire game and cut family are fixed, so the
right endpoint can compute~\eqref{eq:decode-raw-mass} from $y,Z$ without the realized edge maps. No efficiency bound on the labeling strategy is needed.

The left endpoint forms $x$ from its own question and the auxiliary edges. It replaces the marked factor of $A$ by $\F^{n+1}$, giving
\[
 \widetilde A=\prod_{a=1}^T A_a,
 \quad A_a=\begin{cases}\F^{n+1},&a=a^*,\\\F^n,&a\ne a^*,\end{cases}
 \quad B=(\F^{n+1})^T.
\]
Factor the tuple projection as
$B\xrightarrow{\kappa}\widetilde A\xrightarrow{\rho}A$.
The map $\kappa$ uses the identity at the mark and the public
projections elsewhere, so the left endpoint knows it. The remaining
map $\rho$ is the unknown marked constraint and is used only in the
analysis.

Because the marked linear block of every context row is zero,
the left endpoint can form $\widetilde\Gamma=\rho^*\Gamma$ without $\rho$.
It copies the constants and unmarked coefficients and sets all marked coefficients to zero. The left endpoint forms
\[
 \widetilde G(\widetilde R,F)
 =\sigma_x^{\rm od}
   \bigl(W_{\widetilde A}(\widetilde R,F)\circ\kappa\bigr)
\]
and samples $\widetilde q\in\widetilde A$ with probabilities
$m_{\widetilde q}(\widetilde G;\widetilde\Gamma,F_{\rm out})$, putting unused probability on one fixed label. It returns the marked component of $\widetilde q$.

Gate symmetries give the common-pair support of $\widetilde G$. Since word generation commutes with affine pullback, restricting its free rows to $\rho^*L$ gives $G_e$ at context $\Gamma$. By Lemma~\ref{lem:decode-affine-restriction}, for every $Z$ with a clean coordinate, edge tuple $e$ and full label $q$,
\[
 \Pr[\rho(\widetilde q)=q\mid e,Z]\ge 2^{-(s+1)}m_q(G_e;Z).
\]
Now condition on $y,Z$ and average over the input and auxiliary edges jointly. Their conditional law
is $\lambda^{\otimes T}(\cdot\mid y)$. In particular we average over the auxiliary projections, which the left endpoint used
but the right endpoint ignored. Since $q^*$ is fixed given $y,Z$,
\begin{align*}
 \Pr[\rho(\widetilde q)=q^*\mid y,Z]&\ge 2^{-(s+1)}\E_{e\mid y}[m_{q^*}(G_e;Z)]\\
 &=2^{-(s+1)}a_{\max}(y,Z).
\end{align*}
A full match satisfies the marked constraint. Let $\mathcal C$ denote the event that a clean coordinate exists.
Since $0\le a_{\max}\le1$, Lemma~\ref{lem:decode-desmoothing} gives
\[
 \E[\one_{\mathcal C}a_{\max}]\ge\E[a_{\max}]-\Pr[\mathcal C^c]\ge\beta-(1-p_0)^T.
\]
Multiplying by $2^{-(s+1)}$ gives the claimed success bound even when the score depends on $\mathcal C$. Fixing
the shared data, the auxiliary edges and the uniform random number used to sample the left label
gives a deterministic labeling on all input questions. Some fixed choice attains at least the average success probability, proving~\eqref{eq:decode-game-value}.
\end{proof}

For $0<p_0<1$, the least integer satisfying
\eqref{eq:decode-repeat-threshold} is
\[
 T_{\min}=\left\lceil
       \frac{\log(2/\beta)}{-\log(1-p_0)}\right\rceil.
\]
A simpler sufficient choice is any integer
$T\ge p_0^{-1}\log(2/\beta)$, since $1-p_0\le e^{-p_0}$.
If $c=0$, every coordinate is clean and $T=1$ suffices.

\begin{remark}[Symmetric sampling]
Alternatively, the right endpoint can sample $q$ with probabilities $a_q(y,Z)$, assigning any remaining probability to a fixed label and using a coin independent of the left sample.
The conditional match bound on $\mathcal C$ then becomes $2^{-(s+1)}\sum_q a_q^2$. Since $\sum_q a_q\le1$,
we have $a_{\max}^2\le\sum_q a_q^2\le a_{\max}$. Jensen's inequality and the same abort estimate yield
$\val(G)\ge 2^{-(s+1)}[\beta^2-(1-p_0)^T]$. Maximization avoids squaring the extraction score.
\end{remark}

\section{Closing the parameters}\label{sec:closure}
The order of choices is
\[
 (t,\varepsilon,\mu)\ \longrightarrow\ (s,m,\beta)
 \ \longrightarrow\ b\ \longrightarrow\ n\ \longrightarrow\ T
 \ \longrightarrow\ a.
\]
The extraction score $\beta$ fixes a target game value $2^{-(s+2)}\beta$ independent of $n$.
Once the alphabet is known, we take $T$ large enough to attain this guarantee and then choose the completeness error $a$.

\begin{theorem}[The weighted gap]\label{thm:gap}
For rational $0<t<1$ and fixed $0<\varepsilon<(t-B(t))/4$, it is NP-hard
to distinguish graphs with rational edge probabilities satisfying
\[
 \text{YES: }\MC\ge\frac{1+t}{2}-\varepsilon,
 \qquad
 \text{NO: }\MC\le\frac{1+B(t)}{2}+\varepsilon.
\]
\end{theorem}
\begin{proof}
Choose rational $0<\mu<1/2$ with $t\mu\le\varepsilon/4$.
Use extraction with stability excess $\delta=\varepsilon$ to fix
$s,m,\beta,k,d,r$, and set $c=k-2s$. Choose rational
$0<b<2^{-(s+2)}\beta$.
Proposition~\ref{prop:affine} fixes $n=n(b)$. Next take
\[
 (1-2^{-nc})^T\le\beta/2,
 \qquad 0<a<1-b,\qquad 2Ta\le\varepsilon/4.
\]
Start with the corresponding NP-hard affine game gap.
In the YES case, Lemma~\ref{lem:complete} gives a cut of value at least
$(1+t)/2-\varepsilon/2$.
In the NO case, a cut of value at least $(1+B(t))/2+\varepsilon/2$
would give expected odd stability at least $B(t)+\varepsilon$.
Propositions~\ref{prop:mc-extraction} and~\ref{prop:decode-value} would then give game value at least
$2^{-(s+2)}\beta>b$, a contradiction. These stronger half-error
bounds imply the claimed gap.

For fixed $t,\varepsilon$, every alphabet and test parameter is constant.
The graph has $|X|^T 2^{|B|}$ vertices. Enumerate all edge tuples and
all row and table samples, then aggregate their probabilities.
This enumeration takes deterministic polynomial time in the size of the input game. Rational conditional probabilities and the rational parameters
$t,r$ give rational edge weights of polynomial bit length.
\end{proof}

\begin{corollary}[The unweighted gap]\label{cor:unweighted}
The bounds in Theorem~\ref{thm:gap} also hold for the fraction of edges cut in simple unweighted graphs with at least one edge.
\end{corollary}
\begin{proof}
We must control the denominator because deleting loops preserves the cut weight but changes the total weight.
Fix rational $0<\xi<\varepsilon/6$. Before forming the graph, replace each left game
question by $L$ equally likely copies with identical constraints, where $1/L\le\xi$. This preserves game
value, since for fixed right answers all copies have the same best response. The proof of Theorem~\ref{thm:gap}
applies unchanged to this game, including the stronger bounds with error $\varepsilon/2$.

The two independent tuples of copy indices agree with probability $L^{-T}$. A loop requires such
agreement. Deleting loops therefore leaves mass $W\in[1-\xi,1]$ and preserves all cut weights.
Lemma~\ref{lem:walsh} with tolerance $\xi$ changes the optimum on the original scale by at most $\xi$ and gives
$1-2\xi\le |E(J)|/Q\le 1+\xi$. Thus
\[
 \left|\frac{\MC(J)}{|E(J)|}-\frac{\MC(J)}Q\right|=
 \frac{\MC(J)}{|E(J)|}\left|1-\frac{|E(J)|}Q\right|\le 2\xi.
\]
The total additional loss is at most $3\xi<\varepsilon/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $\alpha>\alpha_{\rm GW}$, continuity gives rational $0<t<1$ with $\alpha(1+t)>1+B(t)$.
Choose $\varepsilon>0$ small enough for Theorem~\ref{thm:gap} and for
\[
 \alpha\left(\frac{1+t}2-\varepsilon\right)>\frac{1+B(t)}2+\varepsilon.
\]
A fixed rational threshold between these bounds separates the cases of Corollary~\ref{cor:unweighted} given an $\alpha$-approximation.
\end{proof}

\paragraph{Randomized and quantum algorithms.}
Even an expected ratio $\alpha>\alpha_{\rm GW}$ on every input suffices. Choose $\alpha_{\rm GW}<\alpha'<\alpha$ and use the gap for $\alpha'$.
The returned cut reaches ratio $\alpha'$ with probability at least $(\alpha-\alpha')/(1-\alpha')$, since the ratio is at most one.
Repeating independently and checking the best cut gives a bounded-error decision procedure. Thus a uniform polynomial-time
quantum algorithm returning a classical cut with this expected guarantee would imply $\mathrm{NP}\subseteq\mathrm{BQP}$.
The analogous classical randomized implication is $\mathrm{NP}=\mathrm{RP}$, since no cut in the NO case can pass the test.
Related complexity barriers for quantum state preparation, including for compressed encodings and approximation guarantees measured relative to random assignment, are developed in~\cite{state}.

\begin{corollary}[Min-UnCut]\label{cor:min}
For every fixed $C>1$, approximating the minimum number of uncut edges within a factor of $C$ is NP-hard on simple unweighted graphs.
\end{corollary}
\begin{proof}
We recover the hardness result of~\cite[Theorem~1.1]{minuncut} from Corollary~\ref{cor:unweighted}.
The ratio of the NO lower bound to the YES upper bound on the uncut fraction tends, as $\varepsilon\downarrow0$, to
\[
 \frac{1-B(t)}{1-t}=\frac{2\arccos t}{\pi(1-t)}\longrightarrow\infty\qquad(t\uparrow1).
\]
Choose rational $t$ so that the limit in $\varepsilon$ exceeds $C$, then take $\varepsilon$ small enough to preserve the strict inequality.
\end{proof}

\section{Discussion}\label{sec:conclusion}
To rule out a large cut in the NO case, the decoder must satisfy
more than the allowed fraction $b$ of the game constraints, measured
by weight. Choosing a smaller $b$ may require a larger alphabet.
If the decoder's success bound deteriorated as the alphabet grew,
it could fall below the new value of $b$.

Repetition lets us separate these choices. We first obtain a target
success probability from the extraction bound and choose $b$ below
that target. Once the alphabet is
known, we take enough repetitions to find, with high probability, a
coordinate that every context row ignores. The alphabet affects the number of repetitions,
while the target stays fixed. We can then make the YES error small enough to accommodate all
those repetitions.

One possible direction for further improvement is to reduce the number
of repetitions required by the decoder. A given coordinate is clean with
probability $2^{-nc}$, so the sufficient repetition count grows
exponentially in $nc$. It would be interesting to determine whether the
decoder can tolerate some dependence of the context rows on the selected
coordinate while retaining a success bound independent of the alphabet size.

The resulting reduction still has very large constants. A natural
question is whether a simpler construction could recover labels from
an influential table entry. The tree serves two purposes here. Each
monomial in an evaluated word meets exactly one gate on the noisy
slice, which gives the desired correlation. Averaging over the depth
of that slice also limits the Fourier mass lost by discarding split
indices. Can we obtain both properties in smaller dimension while
preserving the order of parameter choices?

\paragraph{Verification scope.}
The latest version of this note is available on the
\href{https://stuarthadfield.me/research-notes/}{author's website}.
The \href{https://github.com/stuartah/research-notes/tree/main/direct-maxcut}{GitHub repository}
contains the manuscript source, revision history, tree figure generator and
\href{https://github.com/stuartah/research-notes/tree/main/direct-maxcut/source/checks}{finite checks} of
hashing, folding, nested subspaces, affine restriction, decoding,
weight removal and the mixture test. These checks can detect errors
in particular examples. They do not establish the general reduction
or verify the published inputs. The first-page footnote describes the
extensive AI assistance used in preparing the exposition and checks.
Corrections and further simplifications are welcome.

\paragraph{Attribution and licensing.}
This note adapts OpenAI's \emph{A Direct Proof of Optimal Max-Cut Hardness}~\cite{openai}.
Material adapted from that work remains subject to the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License, Version 2.0}.
Original contributions to this note, including the exposition, figure and
corresponding \LaTeX{} source, are licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International License}.
Other third-party material retains its respective licensing terms.
The Apache license and attribution notice accompany both the PDF and source distribution.

\let\originalbibliographylist\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliographylist{#1}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\bibliographystyle{unsrt}
\bibliography{bib}

\appendix
\section{Proofs of the analytic estimates}\label{app:analytic}

\subsection{Majority Is Stablest with a degree cutoff}
\begin{proof}[Proof of Lemma~\ref{lem:mis}]
We use the low-degree form of Majority Is Stablest
\cite[Theorem 4.4, p.~25]{moo}. On the uniform Boolean cube, for fixed $0<t<1$, all sufficiently
small $\eta>0$, and every $g:\{-1,1\}^{\Omega}\to[0,1]$, the conditions
\[
 \Inf_a^{\le \log(1/\eta)/\log2}(g)\le\eta
 \quad(a\in\Omega)
\]
imply
\[
 \Stab_t(g)\le\Gamma_t(\mathbb E[g])
       +C_t\frac{\log\log(1/\eta)}{\log(1/\eta)},
\]
where $C_t$ is a finite constant depending only on $t$, not on
$|\Omega|$.  Here $\Gamma_t(\mu)$ is the Gaussian halfspace
stability in the $[0,1]$ convention. In particular,
$\Gamma_t(1/2)=1/4+\arcsin(t)/(2\pi)$.
The lower bound on atom probabilities in that theorem is $1/2$ for
the uniform cube. The theorem's logarithmic parameter is
$\log(1/(1/2))=\log2$.

Take $0<\eta\le1/4$ so the error is at most
$\xi/4$, put
$K=\max\{1,\lceil\log(1/\eta)/\log2\rceil\}$, and set
$\tau=4\eta$.
For $g=(h+1)/2$, mean zero of $h$ gives $\mathbb E[g]=1/2$.
Every nonconstant Fourier coefficient of $g$ is half that of $h$,
so $\Inf_a^{\le K}(g)=\Inf_a^{\le K}(h)/4<\eta$.
The theorem applies because its cutoff is no larger than $K$.
Finally,
\[
 \Stab_t(h)=4\Stab_t(g)-1
 \le4\Gamma_t(1/2)-1+\xi=B(t)+\xi.
\]
All choices depend only on $t,\xi$, as required.
\end{proof}

\subsection{Centering the cross terms}\label{app:hash-size}
\begin{proof}[Proof of Lemma~\ref{lem:mc-centered}]
Write $c_q(z)=c(q,z)$ and $\chi_q(L)=(-1)^{q(L)}$. Decompose
\[
 \|U(z)\|^2=D(z)+V(z),\qquad b_q(z)=\|c_q(z+J(q))\|^2,\qquad D(z)=\sum_q b_q(z).
\]
Here $V$ consists of the cross terms. Conditional on $J$, each has mean zero over $L$ by character orthogonality. Since $\sum_z D(z)=M$, this proves the mass identity.

\emph{Diagonal terms.} At every $z$,
\[
 D(z)^2\le w_*D(z)+\sum_{q\ne r}b_q(z)b_r(z),
\]
because $b_q(z)\le w_*$. The square of $(\max_zD(z)-w_*)_+$ is therefore bounded by the sum of the last term over $z$. For $q\ne r$, the relative shift $J(q+r)$ is uniform, so
\[
 \E_J\sum_z b_q(z)b_r(z)=\E_j\sum_z\|c_q(z)\|^2\|c_r(z+j)\|^2=w_qw_r/h.
\]
Summing over ordered pairs and applying Cauchy--Schwarz gives $\E\max_zD(z)\le w_*+\sqrt\Delta$.

\emph{Cross terms.} Write $Pg=g-h^{-1}\sum_zg(z)$ for centering and $\|g\|_{\ell^2}^2=\sum_z |g(z)|^2$. Since the spatial mean of $V$ has expectation zero,
\[
 \E\max_z V(z)=\E\max_z(PV)(z)\le\bigl(\E\|PV\|_{\ell^2}^2\bigr)^{1/2}.
\]
Fix any ordering of $H^*$ and put $d_{qr,j}(z)=\langle c_q(z),c_r(z+j)\rangle$. Then
\[
 (PV)(z)=2\sum_{q<r}\chi_{q+r}(L)(Pd_{qr,J(q+r)})(z+J(q)).
\]
Distinct pairs with different sums are orthogonal after averaging over $L$. Consider two distinct pairs $(q,r),(u,v)$ with the same sum $a=q+r=u+v$. Their relative shift is $J(q+u)$. Since $q+u\notin\{0,a\}$, the two functionals $q+u,a$ are linearly independent over $\F$. Thus conditional on $J(a)$ the relative shift is uniform. Changing the summation variable to $z+J(q)$ leaves the first centered function fixed and translates the second uniformly. Their expected inner product vanishes. This argument also covers a pair containing the zero functional.

Only equal pairs remain. Centering is a contraction, so
\[
 \E\|PV\|_{\ell^2}^2=4\sum_{q<r}\E_j\|Pd_{qr,j}\|_{\ell^2}^2
 \le\frac4h\sum_{q<r}w_qw_r=2\Delta,
\]
where the inequality uses Cauchy--Schwarz in the coefficient space and averages over $j$. Adding the two maximum bounds proves the lemma.
\end{proof}

\paragraph{Table size for the abstract estimate.}
For $0<\zeta<1$, it suffices to take
\[
 w_*\le\zeta M/2,\qquad h\ge4(1+\sqrt2)^2/\zeta^2
\]
to ensure $\E\max_z\|U(z)\|^2\le\zeta M$. Under this hypothesis on $w_*$ the order $\zeta^{-2}$ is necessary for general arrays.

Indeed, choose $n=\lceil2/\zeta\rceil$ linearly independent functionals and put $c(q,0)=1$ for each, with all other entries zero. Then $M=n$, $w_*=1$, and the $n$ signs and their $n$ locations are independent and uniform. If $h\le n(n-1)/4$, a collision occurs with probability at least $1-\exp(-n(n-1)/(2h))\ge1-e^{-2}$ by the usual product bound for distinct locations. Given the locations, a bin with three or more signs has expected squared sum at least three. Otherwise, on a collision, choose a double bin. Its squared sum is four with probability $1/2$. If the signs cancel, any other occupied bin still has expected squared sum at least one, since $n\ge3$. Thus the expected maximum is at least $\tfrac52(1-e^{-2})>2$, exceeding $\zeta n$ for all sufficiently small $\zeta$. This example concerns arbitrary coefficient arrays. It gives no size lower bound for the tree reduction.

\subsection{The mixture test for Appendix~\ref{app:curve}}
\begin{lemma}[O'Donnell--Wu test with a degree cutoff]\label{lem:mixture}
Let $1/2<u<1$ and $\xi>0$, with $S(u)$ as in Appendix~\ref{app:curve}. There is a law $P$ on $\{1,\rho_0\}$ with $-1\le\rho_0<0$ and mean $1-2u$, and there are $K\ge1$ and $0<\tau\le1$, such that on every Boolean cube, for $f$ taking values in $[-1,1]$,
\[
 V_P(f):=\tfrac12(1-\E_{\rho\sim P}\Stab_\rho(f))>S(u)+\xi\quad\Longrightarrow\quad
 \max_i\Inf_i^{\le K}(f)\ge\tau.
\]
\end{lemma}
\readingnote{\textbf{Gaussian normalization.} Draw $\rho\sim P$, then standard jointly Gaussian $X,Y$ with correlation $\rho$. The objective $(1-\E[g(X)g(Y)])/2$ is the cut probability for conditionally independent signs of means $g(X),g(Y)$.}

\begin{proof}
Write $G(P)$ for the supremum of the Gaussian rounding value over increasing odd functions into $[-1,1]$. O'Donnell and Wu's $S(u)$ is the infimum of $G(P)$ over the two-point mixtures above, whereas our $S(u)$ is their $\mathrm{GapSDP}(u)$. Their rounding bound~\cite[Theorem~5.2 and Corollary~5.4]{ow} gives $\inf_P G(P)\le S(u)$. Choose $P$ with $G(P)\le\inf_{P'}G(P')+\xi/2$. By Definition~8.6 and Theorem~9.3 of~\cite{ow}, for sufficiently small $\gamma>0$ there is $0<\kappa<1$ such that
\[
 \max_i\sum_{A\ni i}(1-\kappa)^{|A|-1}\widehat f(A)^2\le\gamma\quad\Longrightarrow\quad V_P(f)\le G(P)+\xi/2\le S(u)+\xi.
\]
Only the Gaussian rounding function is required to be odd. The proof of Theorem~9.3 replaces $f$ by its odd part, which cannot lower $V_P$ or raise any of the indicated influences.
Here $\gamma$ makes the dimension-independent error $O((\log(1/\gamma))^{-1/8})$ at most $\xi/2$. Take $\tau=\gamma/2$ and choose $K$ with $(1-\kappa)^K\le\gamma/2$. In each sum the degrees above $K$ contribute at most $\gamma/2$ by Parseval, and the remaining terms contribute at most $\Inf_i^{\le K}(f)$.
\end{proof}

\section{The affine input with its alphabet fixed}
\label{app:affine}

The value-gap statement of the 2-to-1 Games Theorem alone does not give the order of
parameters needed here.  We extract that order from the published
construction of Dinur, Khot, Kindler, Minzer, and Safra (DKKMS)
\cite{dkkms}, following Appendix A of \cite{openai}.
The proof below also explains the conditioning of its sampler.
The parameters $q,r,\beta,\delta,\eta$ and the thresholds $\tau_i$ are local
to this appendix.
Its Grassmann agreement input is unconditional by the expansion theorem
of \cite[Theorem 1.12, p.~12]{kms} and the expansion-to-agreement implications
of \cite[Theorems 1.9--1.11]{bks}. These locators refer to the versions
specified in the bibliography.
The latter theorems use distinct adjacent spaces, whereas the
agreement test below allows the two extensions to coincide.  Their
coincidence probability is
$1/(2^{\dim X-\ell+1}-1)$, independent of the table.
Applying the distinct-neighbor result at half the desired agreement
threshold and then taking the ambient dimension sufficiently large
therefore gives exactly the stated independent-extension input.

To prove Proposition~\ref{prop:affine}, we construct the folded game
and show that each edge map is affine and 2-to-1. For soundness, we turn a successful
labeling into a strategy for the outer game. We then check that the
soundness target alone fixes the alphabet dimension.

\paragraph{Published inputs.}
A binary 3Lin instance is a set of three-variable parity equations.
Write $\operatorname{Gr}(X,\ell)$ for the $\ell$-dimensional subspaces of $X$.
A total linear table assigns a linear function to every such subspace.
Its agreement test samples a uniform $(\ell-1)$-space and two independent
uniform $\ell$-spaces containing it, and checks that the two answers
restrict to the same function on the common space.
We use the following precise parts of DKKMS.  Its Theorem 4.1, derived
from H\aa stad's theorem \cite{hastad}, gives a constant $s_*<1$ and NP-hard regular
binary 3Lin instances with completeness $1-\epsilon$ for arbitrarily
small $\epsilon$, and soundness $s_*$.  Regularity means bounded variable
occurrence, three distinct variables per equation, and at most one
variable shared by distinct equations.
Its Lemma 3.7 gives, at any fixed Grassmann agreement threshold,
integers $q,r\ge0$, $C>0$, and $\alpha(\ell)>0$. For sufficiently large $\ell$
and ambient dimension, an agreeing total linear table has, for an
$\alpha(\ell)$ fraction of $q$-spaces $Q$, a linear function on a
codimension-$r$ space $W\supseteq Q$ agreeing on at least a $C$ fraction
of the $\ell$-spaces between $Q$ and $W$.
Its ordinary list bound, Lemma 3.12, says that maximal occurring
codimension-at-most-$r$ pairs form a bounded list, independent of
ambient dimension, for any fixed $r$ and $\zeta_r>0$ when the thresholds
satisfy $\zeta_i=10^{-9}\zeta_{i+1}^{12}$, the tested dimension is
sufficiently large, and then the ambient dimension is sufficiently large.
We use its covering Lemma 4.10 and the outer-game soundness bound discussed below. We will compare the joint laws of $Q$ and $L$, which avoids the conditional covering estimate in Lemma 4.11.

\paragraph{Questions and a valid edge law.}
Let $Z$ be the set of variables occurring in the instance. Write the equations as $\langle x_e,z\rangle=b_e$ in
$\mathbb F_2^Z$, where $x_e$ is the indicator of its three variables.
Fix $\ell\ge2$ and a tuple length $k_0\ge\ell$, independent of the tree leaf count $k$.  A legitimate tuple $U$ contains $k_0$
disjoint equations, with the additional property that variables from
different tuple equations never occur together in an input equation.
For $V\subseteq Z$ write $X_V=\mathbb F_2^V$, embedded by zero extension, and abbreviate $X_{\operatorname{var}(U)}$ to $X_U$. Let
$H_U=\operatorname{span}\{x_e:e\in U\}$, and let $h_U$ be the linear
function on $H_U$ taking $x_e$ to $b_e$.  Thus $\dim X_U=3k_0$ and $\dim H_U=k_0$.
Before folding, the left questions are $(U,L)$ with $L\le X_U$,
$\dim L=\ell$ and $L\cap H_U=0$.  The right questions are $(V,D)$ with
$\dim D=\ell-1$ and $D\le X_V$. Answers are linear functions, and an
edge requires restriction from $L$ to $D$.

The raw sampler first chooses a legitimate $U$ uniformly. Independently in each
equation block, $V$ retains all three variables with probability
$1-\beta$ and retains a uniform single variable with probability
$\beta$.  It then chooses $D$ uniformly in $\operatorname{Gr}(X_V,\ell-1)$,
and $L$ uniformly among the $\ell$-spaces of $X_U$ containing $D$.
Raw valid acceptance counts invalid outcomes $L\cap H_U\ne0$ as failures. The game retains only valid outcomes and normalizes their weights.
If $f$ blocks were retained in full, $\dim X_V=k_0+2f$ and
$\dim(H_U\cap X_V)=f$.  Counting nonzero vectors gives
\[
 \Pr[D\cap H_U\ne0]\le2^{\ell-k_0},\qquad
 \Pr[L\cap H_U\ne0\mid D\cap H_U=0]\le2^{\ell-2k_0}.
\]
Hence the retained raw mass is at least
$1-\eta$, where $\eta=2^{\ell-k_0}+2^{\ell-2k_0}$.
Independent equation sampling fails legitimacy with probability
$\rho=O(k_0^2/|Z|)$. When $\rho,\eta\le1/4$, the probability of
retaining a sample before either conditioning is at least $1/2$.

\paragraph{Folding by a common representative.}
Two left questions are related when
\[
 L+H_U+H_{U'}=L'+H_U+H_{U'}.
\]
We give a short proof that this is an equivalence relation and that
each class has a common $\ell$-dimensional representative $R$ with
$R+H_U=L+H_U$ for every member.
For a vector in an equation block, call coordinate $i$ singled out if
the other two coordinates are equal and different from coordinate $i$.
Let $I_U(L)$ be the union of these coordinates over vectors of $L$.
Adding a vector of $H_U$ preserves singled-out coordinates.

Related questions have the same set $I$.  Indeed, if $x\in L$ singles
out $i$ in block $e\in U$, write $x=y+h$ with $y\in L'+H_{U'}$ and
$h\in H_U$.  If $e$ is also a block of $U'$, the assertion follows
immediately.  Otherwise separation implies that $\operatorname{var}(U')$
contains at most one variable of $e$, necessarily $i$.  The block of
$U'$ containing $i$ has its other variables outside
$\operatorname{var}(U)$, so $y$ is zero on those variables and singles
out $i$ there.  Symmetry proves equality of the two sets $I$.

In a block, $I_U(L)$ has size $0$, $1$, or $3$ because two different singled-out
coordinates force the third by adding their witnessing vectors.
Reduce a basis of $L$ by equation vectors in every block not wholly in
$I$, so that the reduced vectors are supported on $I$.  Their span
$R$ still has dimension $\ell$, is disjoint from $H_U$, and satisfies
$R+H_U=L+H_U$.
For two legitimate tuples, the intersections between distinct blocks
form a matching, by separation, and distinct blocks intersect in at
most one coordinate.  Since $I$ is contained in both variable sets,
this proves the support identity
\[
 (H_U+H_{U'})\cap\mathbb F_2^I
   =H_I:=\operatorname{span}\{x_e:\operatorname{var}(e)\subseteq I\}.
\]
Here every equation supported in $I$ belongs to both tuples.  A
noncommon block has private coordinates outside the other tuple,
so its coefficient must vanish in a vector supported on $I$. A
common block not contained in $I$ likewise has an outside coordinate.
Thus reduced representatives for related questions satisfy
$R+H_I=R'+H_I$, and consequently $R+H_{U'}=L'+H_{U'}$.
This proves existence of a common representative.  Applying the same
identity to successive related pairs proves transitivity. Reflexivity
and symmetry are immediate.

A folded answer is a linear function $\sigma:R\to\mathbb F_2$.
Unfold it on $(U,L)$ by restricting the unique extension
\[
 \widetilde\sigma_U(r+h)=\sigma(r)+h_U(h)
 \quad(r\in R,\ h\in H_U)
\]
to $L$.  This is an affine bijection $R^*\to L^*$, followed on an edge
by the surjective restriction to $D^*$.  The edge map is therefore
an affine surjection with a one-dimensional linear kernel.
Unfolding is consistent on intersections. The common equation vectors span $H_U\cap H_{U'}$ and have the same prescribed values. The support identity gives
$R\cap(H_U+H_{U'})=0$.  Hence both unfoldings restrict one common
linear extension on $R+H_U+H_{U'}$.

\paragraph{Total tables and geometric first-list thresholds.}
Give arbitrary answers to zero-marginal questions, respecting the folding. Complete the unfolded labeling to a table $F_U$ on every $\ell$-space of $X_U$ by
assigning zero at invalid spaces $L\cap H_U\ne0$.
For a right variable set $V$, let $H(V)$ be the span of all input
equations supported in $V$.  Separation and regularity imply
$H_U\cap X_V=H(V)$ for every containing legitimate $U$.
Thus validity is independent of that choice, and unfolding consistency
gives a well-defined total table $F_V$ satisfying
$F_V[L]=F_U[L]$ for every $\ell$-space $L\le X_V$. This auxiliary table is derived from left answers. The actual right answers are on $(\ell-1)$-spaces.
For every $(\ell+k_0)$-space $K\supseteq H_U$, the entries $F_U[L]$ with $L+H_U=K$ are
restrictions of one linear function $f_K$ with $f_K|_{H_U}=h_U$, by folding within $U$.

Fix a raw soundness target $\delta>0$. Obtain $q,r,C,\alpha(\ell)$ from
the agreement input at threshold $\delta^2/8$. The left player needs just one
linear function that agrees often enough with $F_U$ on subspaces
containing $Q$. Any maximal choice will work. For this first list we replace the power recursion of~\cite[Appendix~A]{openai} by a geometric one. We halve the threshold each time the codimension decreases, setting
\[
 \tau_r=\min\{C/2,1/2\},\qquad
 \tau_i=\tau_r2^{i-r}\quad(0\le i\le r).
\]
A pair $(g,W)$, $Q\le W\le X_U$ of codimension $i\le r$, occurs if
$F_U$ agrees with $g$ on more than a $\tau_i$ fraction of the
$\ell$-spaces between $Q$ and $W$.  It is maximal if it has no
occurring extension to a larger space. Lemma~\ref{lem:affine-invariance} explains why halving suffices.

\begin{lemma}\label{lem:affine-invariance}
If $Q\cap H_U=0$, every maximal first-list pair obeys
$H_U\le W$ and $g|_{H_U}=h_U$, provided
$2^{q-\ell}\le\tau_0/4$ and $e_{k_0}:=2^{\ell+r-2k_0+1}\le\tau_0/4$.
\end{lemma}
\begin{proof}
Write $H'=H_U\cap W$.  A uniform $\ell$-space between $Q$ and $W$
meets $H'$ nontrivially with probability at most
$2^{\ell+\dim H'-\dim W+1}\le e_{k_0}$.
Partition the remaining spaces by $L+H'$.  In a part, table entries
come from one function respecting $h_U$ on $H'$.  If $g$ disagrees
there, agreement on a random complement containing $Q$ has probability
at most $2^{q-\ell}$ because each of its $\ell-q$ independent lifts imposes
one nontrivial linear equation.  Total agreement would be at most
$e_{k_0}+2^{q-\ell}<\tau_i$, a contradiction.
Thus $g|_{H'}=h_U|_{H'}$ and $g$ extends uniquely to
$\widetilde W=W+H_U$ respecting $h_U$.
Identify $W/H'$ with $\widetilde W/H_U$. Each $\ell$-space in this quotient containing the image of $Q$ has exactly $2^{(\ell-q)\dim H'}$ valid lifts containing $Q$ in $W$ and $2^{(\ell-q)\dim H_U}$ in $\widetilde W$, by lifting the remaining basis vectors freely.
Both distributions on quotient spaces are therefore uniform. Agreement depends only on the quotient space, since its preimage in $\widetilde W$ fixes $K=L+H_U$ and the extension and $f_K$ coincide on $H_U$. Restoring the exceptional spaces loses at most $2e_{k_0}$,
so the extension's agreement is greater than $\tau_i/2$.
If $\widetilde W$ has smaller codimension $j<i$, then
$\tau_j\le\tau_i/2$, contradicting maximality.
\end{proof}

\paragraph{Covering for nested subspaces.}
The outer game samples $U,V$ as above and a uniform $q$-space $Q\le X_V$. The players receive $(U,Q)$ and $(V,Q)$ and return assignments on $\operatorname{var}(U)$ and $V$, respectively. The left assignment must satisfy every equation in $U$, and the answers must agree on $V$. We identify assignments with linear forms by the dot product.

Fix $U$. Compare two ways of drawing $Q\le L$ of dimensions $q,\ell$. In the first, draw $L$ uniformly in $X_U$ and then $Q$ uniformly in $L$. In the second, draw $V$ as in the outer game, then $L$ uniformly in $X_V$ and $Q$ uniformly in $L$. The two laws of $(Q,L)$ differ in total variation by at most
\[
 h_\ell=2^{\ell+4}\beta\sqrt{k_0}\qquad(2^\ell\beta\le1/8).
\]
Indeed, this is the covering bound for $L$ alone~\cite[Lemma~4.10, p.~38]{dkkms}, and the two conditional laws of $Q$ given $L$ coincide. In either ambient space we can equivalently draw $Q$ first, then a uniform $L$ containing it, since every $Q$ has the same number of extensions. In particular the second experiment has exactly the outer game's marginal on $(V,Q)$.

Assume the 3Lin value is at most $s_*$. Suppose, toward a contradiction, that raw valid acceptance exceeds $\delta$. Completion can only increase acceptance. For fixed $U$ and a right space $D$, let $p_D(z)$ be the law of $F_U[L]|_D$ for uniform $L\supseteq D$. The right answer is independent of $L$ conditional on $U,D$, so the completed acceptance is at most $\E_D[\max_z p_D(z)]$. Taking a uniform hyperplane of the auxiliary $L$ in either experiment gives respectively a uniform $D$ in $X_U$ or the raw law of $D$. Thus these laws differ by at most $h_\ell$. Writing $\operatorname{acceptance}_U$ for raw valid acceptance given $U$, we obtain by Jensen's inequality, now with $D$ uniform in $X_U$,
\[
 \operatorname{agreement}(F_U)=\E_D[\sum_z p_D(z)^2]\ge\bigl(\operatorname{acceptance}_U-h_\ell\bigr)_+^2.
\]
At least a $\delta/2$ fraction of $U$ have raw acceptance greater than $\delta/2$. For each such $U$, once $h_\ell$ is sufficiently small, agreement exceeds $\delta^2/8$. Call $Q$ good if the first list is nonempty and $Q\cap H_U=0$. Under the first experiment the probability of a good $Q$ is at least $\alpha(\ell)/2$ for large $k_0$, since
\[
 \Pr[Q\cap H_U\ne0]\le\frac{(2^{k_0}-1)(2^q-1)}{2^{3k_0}-1}\le2^{q-2k_0}.
\]

\paragraph{Only the right list must be bounded.}
Fix the left player's choice $(g,W)$ for each good $Q$.
The right player sees $(V,Q)$ and must match $g$ on $W\cap X_V$
without knowing $U$. We show that a compatible answer occurs on a
bounded list often enough that guessing from it succeeds with positive
probability. This is where the list size enters the soundness bound.

Put $\zeta_r=\tau_0/2$ and use the published recursion for the
$\zeta_i$. Choose $\ell>q$ large enough for the agreement input, the ordinary list bound at dimension $\ell-q$ and $2^{q-\ell}\le\tau_0/4$. The remaining condition in Lemma~\ref{lem:affine-invariance} holds for sufficiently large $k_0$.

The right player guesses the restriction $g|_Q$. For each linear
$\gamma$ on $Q$, fix an extension $p_\gamma$ to $X_V$. Subtracting
$p_\gamma$ from an entry that agrees with $\gamma$ makes it vanish on
$Q$, so it descends to the quotient. Define the total table
\[
 T_\gamma[L/Q]=
 \begin{cases}
  \overline{F_V[L]-p_\gamma|_L},&F_V[L]|_Q=\gamma,\\
  0,&F_V[L]|_Q\ne\gamma.
 \end{cases}
\]
Use the published non-strict occurrence condition, agreement at least $\zeta_i$, for these right lists.
Each ordinary maximal list for $T_\gamma$ has size at most a constant
$M_0$, independent of $k_0$.  The right player samples $\gamma$ uniformly, picks a uniform list
pair, lifts it using $p_\gamma$, and takes any fixed linear extension
to $X_V$. For good $Q$, the left player extends $g$ uniformly to $X_U$.
The left player may answer arbitrarily for bad $Q$, as may the right
player for an empty list.

Fix $U$ with raw acceptance above $\delta/2$. For each good $Q$, let
$i\le r$ be the codimension of the chosen $W$. The choice of $(g,W)$
depends only on $(U,Q)$ and precedes the draw of $L$.
Every extension of $g$ satisfies the equations of $U$ by
Lemma~\ref{lem:affine-invariance}.
Let $p$ be the probability that a uniform $\ell$-space of $X_U$
containing $Q$ lies in $W$.  Exact subspace counting gives
\[
 p=\prod_{a=0}^{\ell-q-1}
      \frac{2^{3k_0-q-i}-2^a}{2^{3k_0-q}-2^a}
 \ge p_{\min}:=\frac12\,2^{-r(\ell-q)},
\]
provided $3k_0-r>\ell$.
Indeed, after extracting $2^{-i(\ell-q)}$, the denominator factors
are at most one, and the sum of the numerator deficits is less than
$2^{\ell-3k_0+i}\le1/2$. Now use
$\prod_a(1-x_a)\ge1-\sum_ax_a$ for $0\le x_a\le1$.

We need agreement above $\tau_0/2$ \emph{among the spaces inside $W$}.
To transfer this conditional statement using the unconditional covering
bound, subtract the threshold only on those spaces. Set $\Xi=0$ for bad $Q$ or $L\not\le W$, and otherwise put
\[
 \Xi(Q,L)=\one_{\{F_U[L]=g|_L\}}-\tau_0/2.
\]
In the first experiment, conditional on a good $Q$, its expectation is at least $p(\tau_i-\tau_0/2)\ge p_{\min}\tau_0/2$. As $-\tau_0/2\le\Xi\le1-\tau_0/2$, in the second experiment
\[
 \E\Xi\ge\alpha(\ell)p_{\min}\tau_0/4-h_\ell\ge\alpha(\ell)p_{\min}\tau_0/8
\]
for sufficiently large $k_0$. The same function of $(Q,L)$ works in both experiments because the left player never sees $V$.

In the second experiment let $\mathcal P_+$ consist of pairs $(V,Q)$ with $\E[\Xi\mid V,Q]>0$. Since $\Xi\le1$, their probability is at least $\E\Xi$. On $\mathcal P_+$, $Q$ is good and conditioning further on $L\le W$ gives a uniform $\ell$-space between $Q$ and $W\cap X_V$. On more than a $\tau_0/2$ fraction of these spaces, $F_V[L]=F_U[L]=g|_L$.

For $(V,Q)\in\mathcal P_+$, put
$j=\operatorname{codim}_{X_V}(W\cap X_V)\le i\le r$.
The pair induced by $g-p_\gamma$ on
$(W\cap X_V)/Q$, with $\gamma=g|_Q$, occurs in $T_\gamma$ because
$\zeta_j\le\zeta_r=\tau_0/2$.
It has a maximal occurring
extension. The right player selects one with probability at least
$1/(2^qM_0)$.  Its answer then agrees with $g$ on $W\cap X_V$.
The left player's independent uniform extension agrees with that
answer on all of $X_V$ with probability $2^{-j}\ge2^{-r}$.
This holds for every first-list choice without a bound on that list.
The outer-game strategy therefore succeeds with probability at least
\[
 c_*:=\frac\delta2\,\frac{\alpha(\ell)\tau_0p_{\min}}8\,
       \frac{2^{-r}}{2^qM_0}>0,
\]
independent of $k_0$.
Lemma 5.4 of~\cite[p.~41]{dkkms} gives the outer-game bound for uniform subspace advice. To make the conditioning explicit, start with the underlying repeated game~\cite[Section~3.4, p.~21]{kmsouter} with $q$ independent advice vectors. Its soundness bound $R_{k_0}$ tends to zero since $q$ is fixed and $\beta k_0\to\infty$.

Put $\nu=2^{q-k_0}$.
For any legitimate $U,V$, the space $X_V$ has dimension at least
$k_0$.  A union bound over the nonzero coefficient vectors in
$\mathbb F_2^q$ shows that $q$ independent uniform vectors in $X_V$
are linearly dependent with probability at most $\nu$.
Conditioned on independence, their span is a uniform $q$-space,
and, conditioned on the span, their ordered basis is uniform.
Any strategy receiving only the span can therefore be used in the
vector-advice experiment.  Its unconditioned success probability is
at least $(1-\rho)(1-\nu)$ times its success probability in our
legitimate-tuple, uniform-space experiment.  Consequently our outer
game has value at most
\[
 \frac{R_{k_0}}{(1-\rho)(1-\nu)}.
\]

Take $k_0$ large enough that $\nu\le1/4$ and $R_{k_0}<c_*/4$.
If $\rho\le1/4$, the displayed upper bound is less than $c_*$,
contradicting the decoded strategy.

\paragraph{Closing the parameter order.}
Take $\delta=b/4$.  The agreement and right-list constants fix $\ell$
using only $b$. Set $n=\ell-1$. For a sufficiently large integer $j_0$, take $k_0=j_0^4$ and $\beta=j_0^{-3}$. Then $\beta k_0=j_0$ and $\beta\sqrt{k_0}=1/j_0$. Thus the outer-game bound and $h_\ell$ both vanish, and we can meet $3k_0-r>\ell$, all preceding margins, and the published
ambient-dimension requirements.

Now choose the 3Lin completeness error $\epsilon\le a/(2k_0)$.
Take enough disjoint copies of the resulting instance that $\rho\le1/4$.
This preserves the 3Lin value and all alphabet dimensions.
In the soundness case, raw valid acceptance is at most $\delta$. The retained mass is at
least $1/2$, so the normalized value is at most $2\delta<b$.

For completeness, if a global assignment $z$ satisfies all
equations of a sampled $U$, label the folded representative by
$z|_R$ and the right space by $z|_D$.  The unfolding agrees with
$z$ because $h_U=z|_{H_U}$.
The probability of sampling an unsatisfied equation before
conditioning is at most $k_0\epsilon$. The total retained probability
is at least $1/2$.  Completeness is therefore at least
$1-2k_0\epsilon\ge1-a$, without changing $n$.

All local dimensions and tuple lengths are constants.  There are
polynomially many tuples and constantly many local subspaces and
sampling outcomes per tuple.  Folding, representatives, bases,
and affine edge maps are computable by enumeration and Gaussian
elimination. The probabilities are rational with polynomial bit
length.  This proves the deterministic polynomial reduction and
Proposition~\ref{prop:affine}.

\section{Removing weights with Walsh characters}\label{app:unweighted}
The equivalence of weighted and unweighted MaxCut for approximation is classical~\cite[Theorem~14]{cst}.
We use the cluster construction of~\cite[Appendix~B]{openai} with a different choice of edges. A Walsh expansion lets us control all cuts between two clusters at once. The key is to charge part of the error in proportion to the edge weight.

\begin{lemma}[Removing weights]\label{lem:walsh}
Write $\MC(H)$ for the maximum cut weight. Let $H$ be an $N$-vertex graph with nonnegative rational weights of total mass at most one. Delete loops without renormalizing and combine parallel edges. Let $E$ count the remaining positive pairs and $W$ be their total weight. For fixed $\tau>0$, a deterministic polynomial-time algorithm constructs a simple unweighted graph $J$ and an integer $Q>0$ such that
\[
 \left|\frac{\MC(J)}Q-\MC(H)\right|<\tau,\qquad \left|\frac{|E(J)|}Q-W\right|<\tau.
\]
The graph has $O_\tau(N(E+1)\log(E+2))$ vertices, hence $O_\tau(N^3\log(N+1))$ in the worst case.
\end{lemma}
\readingnote{\textbf{Density and cut error.} Each cluster pair permits $Q=M^2$ edges. The constant Walsh character controls edge density. All characters together control the error for every cut. Dividing both counts by $Q$ preserves the cut fraction.}

\begin{proof}
Take $\tau$ rational, decreasing it if necessary. Choose rational $0<\theta<\min\{1/2,\tau/8\}$ and let $m\ge1$ be least with $4E(m+1)<\theta\tau\,2^m$. Put $G=\F^m$, $M=2^m$ and $Q=M^2$. Each vertex becomes a copy of $G$. For each positive pair $u<v$ of weight $w$, join $x$ in the first copy to $y$ in the second if $B_{x+y}=1$, using a separate binary vector $B$ for each pair.

We choose $B$ by conditional expectations. Start with independent Bernoulli variables $B_g$ of mean $w$ and the potential
\[
 \Phi=\sum_{\chi,\ \sigma=\pm1}\prod_{g\in G}\bigl(1+\theta\sigma\chi(g)(B_g-w)\bigr),
\]
where $\chi$ ranges over all $M$ Walsh characters, including the constant one. The expectation is $2M$. Fix the bits in order, always choosing a value in the support that does not increase this expectation conditional on the bits already fixed. Unfixed factors have mean one. Thus each comparison uses only sums and products of rationals of polynomial bit length, and the final $\Phi$ is at most $2M$.

Let $D=\max_\chi|\sum_g\chi(g)(B_g-w)|$. Take a maximizing character and the sign making this sum nonnegative. Each product in $\Phi$ is positive, so $\log(1+z)\ge z-z^2$ for $|z|\le1/2$ gives
\[
 \theta D\le\log(2M)+\theta^2\sum_g(B_g-w)^2\le m+1+\theta^2(2Mw+D).
\]
Indeed, $(B_g-w)^2\le B_g+w$ and the constant character gives $\sum_g B_g\le Mw+D$. Thus $D/M\le4\theta w+2(m+1)/(\theta M)$.

The matrix $(B_{x+y}-w)_{x,y\in G}$ has Walsh eigenvectors with eigenvalues $\sum_g\chi(g)(B_g-w)$, hence operator norm $D$. For subsets $S,T$ of the two clusters, replacing each edge indicator by $w$ changes the sum over $S\times T$ by at most $D\sqrt{|S||T|}$. For a cut with fractions $a_u,a_v$ on the positive side, the two crossing rectangles together therefore cost at most $MD$, since
\[
 \sqrt{a_u(1-a_v)}+\sqrt{(1-a_u)a_v}\le1
\]
by Cauchy--Schwarz. The full rectangle costs at most $MD$ as well. Summing over pairs and dividing by $Q$ bounds both errors by $4\theta W+2E(m+1)/(\theta M)<\tau$.

For a cut the replacement gives $\sum_{u<v} w_{uv}(a_u(1-a_v)+(1-a_u)a_v)$ on this scale. This is the expected weight of a cut of $H$ with independent vertex choices, hence at most $\MC(H)$. Conversely, an optimal cut of $H$ puts each cluster entirely on one side and attains $\MC(H)$ after replacement. This gives the first claim. Full rectangles give the second.

Finally $m=O_\tau(\log(E+2))$, since $2^m/(m+1)$ grows exponentially. If $m>1$, minimality gives $M\le8Em/(\theta\tau)$. This proves the size bound on $NM$ and ensures polynomial running time.
\end{proof}

\section{The full MaxCut approximation curve}\label{app:curve}
What fraction of edges can we cut if we know that the optimum is at least $u$? For a loopless graph $G$ with nonnegative weights of positive total mass $W$, write
\[
 \mathrm{SDP}(G)=\max_{\|v_i\|=1}\frac1{2W}\sum_{i<j}w_{ij}\bigl(1-\langle v_i,v_j\rangle\bigr),
 \qquad S(u)=\inf_{G:\,\mathrm{SDP}(G)\ge u}\frac{\MC(G)}W.
\]
O'Donnell and Wu~\cite{ow} determined this curve, gave a rounding algorithm attaining it up to arbitrary additive error, and obtained matching hardness under the Unique Games Conjecture via KKMO~\cite{kkmo}. Here we combine their analytic test with the direct tree reduction. This gives a second route to the hardness implication, independent of the Unique Games theorem. The analytic input is Lemma~\ref{lem:mixture}.

To see where it helps, let $t_*$ minimize the ratio in Section~\ref{sec:intro}. For $u\ge(1+t_*)/2$ the familiar expression $(1+B(2u-1))/2$ already gives $S(u)$~\cite[Section~2.2]{ow}. The mixture below also covers the rest of the curve.

\begin{corollary}[Direct reduction for the curve]\label{cor:curve}
Fix $1/2<u<1$ and $0<\varepsilon<(u-S(u))/2$. It is NP-hard to distinguish the following two cases for a simple unweighted graph $J$ with at least one edge.
\[
 \frac{\MC(J)}{|E(J)|}\ge u-\varepsilon\qquad\text{or}\qquad\frac{\MC(J)}{|E(J)|}\le S(u)+\varepsilon.
\]
\end{corollary}
\readingnote{\textbf{Curve versus ratio.} The Goemans--Williamson approximation ratio measures the guarantee relative to the optimum. At a given promise $u$, the curve gives an absolute fraction of all edges. A cut of fraction $u$ certifies $\mathrm{SDP}(G)\ge u$, so the rounding bound applies. Corollary D.1 gives the matching hardness with additive slack.}

The interval for $\varepsilon$ is nonempty. A triangle has SDP value $3/4$ and cut fraction $2/3$, settling $u=3/4$. Mix it by weighted disjoint union with one edge for $u>3/4$, or with a sufficiently large even clique for $u<3/4$. The clique has SDP and cut fractions both $n/(2(n-1))<u$, as follows by summing the inner products of unit vectors and using $\|\sum_i v_i\|^2\ge0$, with equality for a balanced cut. Choosing the weights to give SDP value $u$ leaves a positive triangle weight, so $S(u)<u$.

\begin{proof}
Fix rational $0<\mu\le\xi<\varepsilon/8$ and take $P,K,\tau$ from Lemma~\ref{lem:mixture}. Set $\eta=\xi$ in Lemma~\ref{lem:score} to fix $s,m,\beta$.

\emph{One correlation for the whole slice.} Modify Section~\ref{sec:test} by dropping the minus sign on the second word and drawing a single $\rho\sim P$ for the entire slice. Given $\rho$, couple each pair of corresponding slice entries independently with correlation $\rho$. Resampling $\rho$ separately for each entry would replace $\E[\rho^j]$ by $(\E\rho)^j$ in degree $j$.

The calculation in~\eqref{eq:tf-correlation} holds also for negative correlations. When all constraints are satisfied, evaluation cuts the edge with probability $(1-(1-2u)r^{2d})/2\ge u-\mu$. Thus the YES value is at least $u-\mu-2Ta$. For any cut the two queries now have the same sign convention. The mixed terms vanish by parity as in Lemma~\ref{lem:test-stability}, giving
\[
 \operatorname{cut}(\sigma)=\E[V_P(\overline G_y)]-\tfrac12\E[\Stab_\rho(\overline A_y)]\le\E[V_P(\overline G_y)].
\]
Indeed, every degree of $\overline A_y$ in the slice entries is even.

\emph{Extraction and decoding.} If the cut has value at least $S(u)+2\xi$, the event $V_P(\overline G_y)>S(u)+\xi$ has probability at least $\xi$, since $V_P\le1$. This event depends only on $y,D,R,F_{\rm out}$. Lemma~\ref{lem:mixture} supplies the influential entry, so Lemma~\ref{lem:score} gives the score bound~\eqref{eq:mc-extraction-score}. Choose rational $0<b<2^{-(s+2)}\beta$, obtain $n$, then take $T$ satisfying~\eqref{eq:decode-repeat-threshold} and $0<a<1-b$ with $2Ta\le\xi$. Proposition~\ref{prop:decode-value} contradicts the NO promise. The ideal gap is therefore $u-2\xi$ versus $S(u)+2\xi$.

\emph{Rational weights and normalization.} With the tree fixed, replace the mixing probability and $\rho_0$ by rational approximations in their allowed ranges. Writing $p=P(\{\rho_0\})$, couple the two mixture choices and then the bit flips for each of the at most $2^s N$ pairs. For approximations $p',\rho'_0$ the total variation error is at most $|p-p'|+2^s N|\rho_0-\rho'_0|/2$. Fixed rational choices therefore change every cut value by at most $\xi$.

Apply this construction to the game with copied left questions from Corollary~\ref{cor:unweighted}. Its proof uses only the independent edge draws conditional on $y$ and Lemma~\ref{lem:walsh} for the normalization step. These are unchanged by the mixture. The extra loss is at most $3\xi$, so the total loss on either side is at most $2\xi+\xi+3\xi=6\xi<\varepsilon$. All choices are fixed constants, and the enumeration in Theorem~\ref{thm:gap} remains polynomial.
\end{proof}

\section{Comparison with the original proof}\label{app:comparison}
\href{https://github.com/stuartah/research-notes/blob/f342248c79890a13af80679d3ae80cac5eceeb04/direct-maxcut/Direct_MaxCut_Research_Note_v1.pdf}{Version 1.0} is archived on GitHub. Write $c=k-2s$. In the source column $p_0=2^{-n(2k-2s)}$. The source score $p_*\theta$ and this note's $\beta$ need not agree.
\begin{center}\begin{minipage}{\linewidth}\centering\captionof{table}{Sufficient bounds in the three analyses}\label{tab:comparison}\medskip\par
\small\renewcommand{\arraystretch}{1.38}
\begin{tabular}{@{}lccc@{}}
\hline
 & OpenAI~\cite{openai} & Version 1.0 & Version 1.1\\\hline
Upper bound on $w_*/M$ & $\zeta^2/128$ & $\zeta^2/32$ & $\zeta/2$\\
Table size & $O(\zeta^{-10})$ & $O(\zeta^{-4})$ & $O(\zeta^{-2})$\\
Split loss & $\frac{s}{2em\mu}$ & $\frac{se^{-2\mu}}{2em\mu}$ & $\frac{se^{-2\mu}}{2em\mu}$\\
Restriction factor & $2^{2s}$ & $2^{s+1}$ & $2^{s+1}$\\
Right endpoint & maximizes & samples & maximizes\\
Sufficient $T$ (round up) & $1/(p_0(p_*\theta)^2)$ & $2^{nc}\log(2/\beta^2)$ & $2^{nc}\log(2/\beta)$\\
Game value at least & $2^{-2s}p_*\theta/2$ & $2^{-(s+2)}\beta^2$ & $2^{-(s+2)}\beta$\\\hline
\end{tabular}
\end{minipage}\end{center}

\paragraph{Extraction.}
The first two rows concern only the hashing estimate with target $\zeta M$, $0<\zeta<1$.
The source bounds follow from the choices at the end of the proof of Lemma~6.1
in~\cite[p.~17]{openai}: $\gamma=\zeta^2/128$ and $D=512/\zeta^2$, so
$192D^4/\zeta^2$ has order $\zeta^{-10}$.
Centering replaces the two truncations of source Lemma~6.1 and the single truncation of version 1.0.
The sharpness example in Appendix~\ref{app:analytic} concerns the last column's dispersion condition. At common
admissible parameters the score bound in Proposition~\ref{prop:mc-extraction} increases from $\Lambda^2/(32K^2 N)$ in version 1.0 to $\Lambda/(2KN)$.

\paragraph{Decoding.}
Source Equation (8.2) already uses a maximizing right endpoint. The difference is which mass it maximizes. In our notation the two scores are
\[
 \underbrace{m_q(T_r\,\E_{e\mid y}G_e;Z)}_{\text{source Eq. (8.2)}}\qquad\text{and}\qquad
 \underbrace{\E_{e\mid y}[m_q(G_e;Z)]}_{\text{Eq. \eqref{eq:decode-raw-mass}}}.
\]
Lemma~\ref{lem:decode-desmoothing} compares the expected maxima after averaging over the uniform context. It requires no pointwise comparison at a common fixed context.

Source Equations (8.4)--(8.6) plant zeros in both context and latent noise rows. Both versions of this note choose an already clean coordinate in a uniform context, with abort probability $(1-2^{-nc})^T$. Counting only lifts with common pair sums gives the restriction factor in Lemma~\ref{lem:decode-affine-restriction} (compare source Lemma~8.3).

\paragraph{Other retained refinements.}
Oddness forces a nonzero root index. Keeping that term in the split-count telescoping improves the source's $s/(2em\mu)$ estimate to $se^{-2\mu}/(2em\mu)$ in Lemma~\ref{lem:tf-projection}.

Appendix~\ref{app:affine} replaces the power recursion with geometric thresholds $\tau_i=\tau_r 2^{i-r}$ for the unbounded left list. Bounded right lists retain the published recursion. Comparing the joint laws of $Q\le L$ uses only unconditional covering. The right list allows the codimension to drop under intersection with $X_V$.

\paragraph{Unweighted graphs.}
Version 1.0 used intervals in a prime field. With $N$ vertices and $E$ positive pairs it produced $O_\tau(N(E+1)^2\log^2(E+2))$ vertices. Appendix~\ref{app:unweighted} uses Walsh characters and conditional expectations, giving $O_\tau(N(E+1)\log(E+2))$ vertices. It also controls the total edge count on the same scale as the optimum. This allows the cut fractions in Appendix~\ref{app:curve} to be compared after deleting loops and removing weights.

\end{document}